\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.05in]{geometry}
\usepackage{booktabs,microtype,array}
\makeatletter
\newcommand{\needspace}[1]{\par\penalty-100\begingroup\setlength{\dimen@}{#1}\dimen@ii\pagegoal
  \advance\dimen@ii-\pagetotal\ifdim\dimen@>\dimen@ii\newpage\fi\endgroup}
\makeatother
\usepackage{lmodern,textcomp}
\usepackage{listings,xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Strongly regular graphs on 160, 232, 261 and 280 vertices from fusions of orbitals of PGammaL(2,8) and 2**4:(S3xS3)},pdfauthor={Anton Koval'}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{construction}[theorem]{Construction}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\srg}{\mathrm{srg}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\PG}{\mathrm{PG}}

\newcommand{\PGaL}{\mathrm{P\Gamma L}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\brk}{\allowbreak{}}
\newcommand{\Pone}{\mathcal P}
\newcommand{\Ptwo}{\mathcal L}
\newcommand{\Eset}{\mathcal E}
\title[Strongly regular graphs on 160, 232, 261 and 280 vertices]{\texorpdfstring{Strongly regular graphs on $160$,
$232$, $261$ and $280$ vertices from fusions of orbitals of $\PGaL(2,8)$ and $2^4{:}(S_3\times
S_3)$}{Strongly regular graphs on 160, 232, 261 and 280 vertices}}
\author{Anton Kova\v{l}}
\address{AI Lead, V\'UB banka, Bratislava, Slovakia\newline ORCID 0009-0009-3182-6626}
\email{akoval@pobox.sk}
\date{October 2026. Draft, version 3. Code and data: see the Data availability statement.}

\begin{document}

\begin{abstract}
We construct strongly regular graphs with parameters $(160,54,18,18)$, $(232,63,14,18)$, $(261,64,14,16)$ and
$(280,63,14,14)$, and hence also their complements. All four parameter sets were marked ``?'' (existence unknown) in
Brouwer's online table on 11 and 12 October 2026; they are the parameters of the hypothetical partial geometries
$\mathrm{pg}(9,5,3)$, $\mathrm{pg}(7,8,2)$, $\mathrm{pg}(8,7,2)$ and $\mathrm{pg}(9,6,2)$. We give eight pairwise
non-isomorphic graphs: three on $160$ vertices, one on $232$, two on $261$ and two on $280$. None of them is geometric.
As far as we can determine, they are the first graphs known with these parameters.

Five of the graphs have a short description over the projective line $\PG(1,8)$ and its quadratic extension
$\PG(1,64)$. The vertices are pairs of points of $\PG(1,8)$ or conjugate pairs of points of
$\PG(1,64)\setminus\PG(1,8)$, each carrying a label in $\F_8^*$, together with a small orbit of points, pairs, or
conjugate pairs. Adjacency is decided by cross ratios: for two labelled vertices on disjoint pairs, the quotient (or
the product) of the two labels must equal the cross ratio of the two pairs or its inverse; for pairs sharing a point it
must equal $1$, and a labelled pair and a conjugate pair are adjacent when their cross ratio is a primitive cube root
of unity. The ``quotient'' graphs on $232$, $261$ and $280$ vertices have the
automorphism group $(\SL(2,8)\times C_7)\rtimes C_6\cong\GL(2,8)\rtimes C_6$ of order $21168$; the two ``product''
graphs have $C_2\times\PGaL(2,8)$, of order $3024$. One graph on $160$ vertices lives on the $16$ cells of a $4\times4$
grid and three copies of the $48$ flags of its even transversals; its automorphism group is
$C_3\times2^4{:}(S_3\times S_3)$, of order $1728$. The other two graphs on $160$ vertices have automorphism groups of
orders $1728$ and $576$.

The graphs were found by a computer search over fusions of orbitals of groups acting with two or three orbits, using
the GAP library of tables of marks; the search reported five graphs, and enumerating all fusions of the same group
actions gave three more. We do not classify the graphs with these parameters. The same constructions over $\PG(1,q)$
give, for $q=4$, the classical skew-lines graph of $\PG(3,2)$ and a second known $\srg(35,16,6,8)$, and no strongly
regular graph for $q=16$ or $q=32$
under the groups searched (complete solver verdicts): within this model the graphs for $q=8$ appear to be sporadic.
Strong regularity of every graph is checked by an exact, standalone, standard-library Python program, the
constructions are re-implemented from the text of this paper, and all computer results were reproduced by an
independent audit with separately written code and checked again by a referee with its own code.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{strongly regular graph} $\srg(v,k,\lambda,\mu)$ is a $k$-regular graph on $v$ vertices, neither complete nor
edgeless, in which two adjacent vertices have exactly $\lambda$ common neighbours and two distinct non-adjacent
vertices exactly $\mu$. Equivalently, its adjacency matrix $A$ satisfies $A^2=kI+\lambda A+\mu(J-I-A)$. Brouwer
maintains a table of feasible parameter sets with $v\le1300$ and their status \cite{BrouwerTable}; the book of Brouwer
and Van Maldeghem \cite{BvM} contains the same table as of its publication.

A partial geometry $\mathrm{pg}(s,t,\alpha)$ has lines of size $s+1$, $t+1$ lines on every point, and for every
non-incident point--line pair exactly $\alpha$ points of the line are collinear with the point. Its collinearity graph
is an $\srg\bigl((s+1)(st+\alpha)/\alpha,\ s(t+1),\ s-1+t(\alpha-1),\ \alpha(t+1)\bigr)$, and a strongly regular graph
with these parameters is called \emph{pseudo-geometric}. It is \emph{geometric} if it is the collinearity graph of such
a geometry \cite[Ch.~1]{BvM}. The four parameter sets of this paper are pseudo-geometric
(Table~\ref{tab:params}). For $(160,54,18,18)$ the table records that $\mathrm{pg}(9,5,3)$ does not exist, so a graph
with these parameters cannot be geometric. For the other three sets the table asks whether the partial geometry
exists. The table recorded no graph for any of the four sets.

\begin{table}[ht]
\caption{The parameter sets. ``Comment'' is the comment in \cite{BrouwerTable} as read on 12 October 2026, where
each row was marked ``?''. The eigenvalues follow from the parameters. ``Del.'' is the Delsarte clique bound $1-k/s$
and ``Hoff.'' the Hoffman coclique bound $v(-s)/(k-s)$.}\label{tab:params}
\centering\small
\begin{tabular}{@{}lllrr>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
parameters & spectrum & complement & Del. & Hoff. & comment in \cite{BrouwerTable}\\
\midrule
$(160,54,18,18)$ & $54^1\,6^{75}\,(-6)^{84}$ & $(160,105,68,70)$ & $10$ & $16$ & pg(9,5,3) does not exist (no 2-graph$^*$ for line graph)\\
$(232,63,14,18)$ & $63^1\,5^{144}\,(-9)^{87}$ & $(232,168,122,120)$ & $8$ & $29$ & pg(7,8,2)?\\
$(261,64,14,16)$ & $64^1\,6^{144}\,(-8)^{116}$ & $(261,196,147,147)$ & $9$ & $29$ & pg(8,7,2)?\\
$(280,63,14,14)$ & $63^1\,7^{135}\,(-7)^{144}$ & $(280,216,166,168)$ & $10$ & $28$ & pg(9,6,2)?\\
\bottomrule
\end{tabular}
\end{table}

\needspace{10\baselineskip}
\begin{theorem}\label{thm:main}\leavevmode
\begin{enumerate}
\item There exist strongly regular graphs with parameters $(160,54,18,18)$, $(232,63,14,18)$, $(261,64,14,16)$ and
$(280,63,14,14)$. On these parameter sets there are at least $3$, $1$, $2$ and $2$ pairwise non-isomorphic graphs,
listed in Table~\ref{tab:graphs}.
\item The graphs $\Gamma_{232}$, $\Gamma_{261}^{Q}$, $\Gamma_{261}^{P}$, $\Gamma_{280}^{Q}$, $\Gamma_{280}^{P}$ of
Construction~\ref{con:pg18} are defined over $\PG(1,8)\subset\PG(1,64)$ by cross ratios. The group
$\Gamma_8=(\SL(2,8)\times C_7)\rtimes(C_3\times C_2)$ of order $21168$ acts on the three ``quotient'' graphs
$\Gamma^Q$ and is their full automorphism group; $C_2\times\PGaL(2,8)$ acts on the two ``product'' graphs $\Gamma^P$
and is their full automorphism group.
\item The graph $\Gamma_{160}^{(1)}$ of Construction~\ref{con:160} lives on the cells of a $4\times4$ grid and three
copies of the flags of its even transversals; $\Aut\Gamma_{160}^{(1)}\cong C_3\times2^4{:}(S_3\times S_3)$, of order
$1728$. The graphs $\Gamma_{160}^{(2)}$ and $\Gamma_{160}^{(3)}$ are fusions of orbitals of $2^4{:}(S_3\times S_3)$
acting on $96+48+16$ points, with automorphism groups of orders $1728$ and $576$.
\item None of the eight graphs is geometric. $\Gamma_{160}^{(i)}$, $\Gamma_{280}^{Q}$ and $\Gamma_{280}^P$ have no
Delsarte clique at all; $\Gamma_{261}^P$ and $\Gamma_{261}^Q$ have only $46$ resp.\ $100$ Delsarte cliques, fewer than
the $232$ lines of a $\mathrm{pg}(8,7,2)$; and no subfamily of the $513$ Delsarte cliques of $\Gamma_{232}$ partitions
its edge set.
\end{enumerate}
\end{theorem}

\emph{What is proved by hand, and what by computer.} The constructions, the valencies, the invariance of each graph
under the named group (hence the lower bounds on $|\Aut|$), the orbit structure of that group, the local graph of a
point of $\Gamma_{261}^Q$ and several cliques and cocliques are proved by hand (Section~\ref{sec:con}). We have not
written a complete hand proof of the values of $\lambda$ and $\mu$; strong regularity of every graph is established by
exact computation, by several programs written independently of each other (Section~\ref{sec:verify}), among them one
written from the text of Section~\ref{sec:con} alone. The orders of the automorphism groups, the non-isomorphism, the
clique and coclique counts behind ``not geometric'' and the family results of Section~\ref{sec:family} are computer
results. Table~\ref{tab:status} lists every claim.

\emph{Scope.} Every completeness statement in this paper concerns all unions of orbitals of one stated group action
(``all fusions of one action''). We make no classification claim for any of the four parameter sets: there may be
further graphs with these parameters, with other groups or with no symmetry at all.

\emph{Relation to earlier work.} In earlier papers we found strongly regular graphs as unions of orbitals of
transitive permutation groups \cite{KovalZ} and of groups acting with two orbits \cite{KovalMO}. The present graphs
come from the next step of the same programme: the search of \cite{KovalMO} extended to three orbits and to direct
products $G\times C_m$ (Section~\ref{sec:search}). None of the eight graphs is vertex-transitive: each automorphism group has at least two orbits on vertices
(Table~\ref{tab:graphs}). So no search over transitive actions could have found them.

\subsection*{Conventions}
An $\srg(v,k,\lambda,\mu)$ has the eigenvalues $k>r>s$ with
$r,s=\frac12\bigl(\lambda-\mu\pm\sqrt{(\lambda-\mu)^2+4(k-\mu)}\bigr)$. A clique $C$ has $|C|\le1-k/s$ (Delsarte bound); a clique attaining it is a \emph{Delsarte clique}, and every vertex
outside it has exactly $|C|(k-|C|+1)/(v-|C|)$ neighbours in it. A coclique $S$ has $|S|\le v(-s)/(k-s)$ (Hoffman
bound); a coclique attaining it is a \emph{Hoffman coclique}, and every vertex outside it has exactly $k|S|/(v-|S|)$
neighbours in it \cite[Ch.~1]{BvM}. If $\Gamma$ is the collinearity graph of a partial geometry, its lines are
cliques whose size equals the Delsarte bound of $\Gamma$, i.e.\ Delsarte cliques, and they partition the edge set; so a pseudo-geometric graph
whose Delsarte cliques do not contain a partition of the edge set is not geometric. Groups are named as in the ATLAS
and as in GAP's \code{StructureDescription}; ``$:$'' is a split extension. TomLib class numbers refer to the GAP package
TomLib \cite{TomLib} version 1.2.11 with GAP 4.12.1 \cite{GAP}. Notation: $\Pone$, $\Ptwo$, $\Eset$ are the sets of points,
pairs and conjugate pairs of Section~\ref{sec:cr}; $\Gamma_q$ ($q$ a power of $2$) denotes a group (Proposition~\ref{prop:inv}
and Section~\ref{sec:family}), while $\Gamma_{232}$, $\Gamma^\star_{261}$, $\Gamma^\star_{280}$ and $\Gamma^{(i)}_{160}$, indexed by the
number of vertices, denote graphs; $W$ denotes the group $2^4{:}(S_3\times S_3)$ of Section~\ref{sec:160}.

\begin{table}[ht]
\caption{The eight graphs ($\Pone$, $\Ptwo$, $\Eset$: notation of Section~\ref{sec:cr}). ``No.'' is the label used in the
data files (Data availability). ``Orbits'' are the orbits of $\Aut$ on vertices. All entries are computer results except
the constructions; Section~\ref{sec:con} proves $|\Aut|\ge$ the order listed for $\Gamma_{232}$, $\Gamma^{P}$, $\Gamma^{Q}$ and $\Gamma^{(1)}_{160}$ by
hand.}\label{tab:graphs}
\centering\small
\begin{tabular}{@{}lllrll@{}}
\toprule
No. & graph & construction & $|\Aut|$ & $\Aut$ & orbits\\
\midrule
G160 & $\Gamma^{(1)}_{160}$ & grid and flags (Constr.~\ref{con:160}) & $1728$ & $C_3\times2^4{:}(S_3\times S_3)$ & $144+16$\\
G160b & $\Gamma^{(2)}_{160}$ & fusion, $2^4{:}(S_3\times S_3)$ on $96+48+16$ & $1728$ & $C_3{:}(2^4{:}(S_3\times S_3))$ & $144+16$\\
G160c & $\Gamma^{(3)}_{160}$ & fusion, $2^4{:}(S_3\times S_3)$ on $96+48+16$ & $576$ & $2^4{:}(S_3\times S_3)$ & $96+48+16$\\
G232 & $\Gamma_{232}$ & quotient rule on $\Eset\times\F_8^*\cup\Ptwo$ & $21168$ & $\GL(2,8)\rtimes C_6$ & $196+36$\\
G261a & $\Gamma^{P}_{261}$ & product rule on $\Ptwo\times\F_8^*\cup\Pone$ & $3024$ & $C_2\times\PGaL(2,8)$ & $216+36+9$\\
G261b & $\Gamma^{Q}_{261}$ & quotient rule on $\Ptwo\times\F_8^*\cup\Pone$ & $21168$ & $\GL(2,8)\rtimes C_6$ & $252+9$\\
G280a & $\Gamma^{P}_{280}$ & product rule on $\Ptwo\times\F_8^*\cup\Eset$ & $3024$ & $C_2\times\PGaL(2,8)$ & $216+36+28$\\
G280b & $\Gamma^{Q}_{280}$ & quotient rule on $\Ptwo\times\F_8^*\cup\Eset$ & $21168$ & $\GL(2,8)\rtimes C_6$ & $252+28$\\
\bottomrule
\end{tabular}
\end{table}

\section{The constructions}\label{sec:con}

\subsection{\texorpdfstring{Cross ratios over $\F_8\subset\F_{64}$}{Cross ratios over F8 in F64}}\label{sec:cr}
Let $\F_{64}\supset\F_8$, and write $\sigma\colon x\mapsto x^8$ for the involutory automorphism of $\F_{64}$ over $\F_8$.
Points of $\PG(1,64)$ are written $\langle u\rangle$ with $u\in\F_{64}^2\setminus\{0\}$; for $u=(u_1,u_2)$ and
$w=(w_1,w_2)$ put $[u,w]=u_1w_2+u_2w_1$ (the determinant; signs do not matter in characteristic $2$, so $[u,w]=[w,u]$).
We use three sets of objects:
\begin{itemize}
\item $\Pone=\PG(1,8)$, the $9$ points of the subline;
\item $\Ptwo$, the $36$ unordered pairs of distinct points of $\Pone$;
\item $\Eset$, the $28$ pairs $\{e,e^\sigma\}$ with $e\in\PG(1,64)\setminus\PG(1,8)$ (these are the $56$ points off the
subline, paired by $\sigma$).
\end{itemize}
Both $\Ptwo$ and $\Eset$ consist of $2$-subsets of $\PG(1,64)$, and any two distinct members of $\Ptwo\cup\Eset$ are
disjoint unless both lie in $\Ptwo$ and share a point. For disjoint $2$-subsets $X=\{a,b\}$ and $Y=\{c,d\}$ put
\[ \chi(X,Y)=\frac{[a,c]\,[b,d]}{[a,d]\,[b,c]}, \]
computed with any representatives; the value does not depend on them, since numerator and denominator are homogeneous
of the same degree in each of $a,b,c,d$.

\begin{lemma}\label{lem:cr}
Let $X,Y$ be disjoint $2$-subsets of $\PG(1,64)$.
\begin{enumerate}
\item Swapping $a$ and $b$, or $c$ and $d$, replaces $\chi$ by $\chi^{-1}$, and $\chi(Y,X)=\chi(X,Y)$. So the unordered
pair $\{\chi(X,Y),\chi(X,Y)^{-1}\}$ depends only on $\{X,Y\}$.
\item $\chi(X,Y)\notin\{0,1\}$.
\item If $X,Y\in\Ptwo$ or $X,Y\in\Eset$, then $\chi(X,Y)\in\F_8^*\setminus\{1\}$. If $X\in\Ptwo$ and $Y\in\Eset$, then
$\chi(X,Y)^9=1$.
\item $\chi(gX,gY)=\chi(X,Y)$ for every $g\in\GL(2,64)$, and $\chi(X^\phi,Y^\phi)=\chi(X,Y)^2$ for
the Frobenius map $\phi\colon(u_1,u_2)\mapsto(u_1^2,u_2^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) is immediate from $[u,w]=[w,u]$. (2) The denominator and numerator are non-zero because the four points are
distinct. The Pl\"ucker relation $[a,b][c,d]+[a,c][b,d]+[a,d][b,c]=0$ (valid in characteristic $2$ without signs) shows
$[a,c][b,d]=[a,d][b,c]$ iff $[a,b][c,d]=0$, which is false. (3) Apply $\sigma$ coordinatewise. Points of $\Pone$ are
fixed and $\sigma$ swaps the two points of a member of $\Eset$. For $X,Y\in\Ptwo$ nothing moves, for $X,Y\in\Eset$
both pairs are swapped, so in both cases $\chi^\sigma=\chi$ by (1), i.e.\ $\chi\in\F_8$. For $X\in\Ptwo$, $Y\in\Eset$ only
$c,d$ are swapped, so $\chi^8=\chi^{-1}$. (4) $[gu,gw]=\det(g)[u,w]$ and $\det g$ cancels; $\phi$ is a field automorphism
applied to all coordinates.
\end{proof}

Fix a generator $\omega$ of $\F_8^*$ and the two primitive cube roots of unity $\zeta,\zeta^2\in\F_4\subset\F_{64}$.
Since $3\mid 9$, they are among the values allowed for $\chi(X,Y)$ with $X\in\Ptwo$, $Y\in\Eset$ by Lemma~\ref{lem:cr}(3).

\begin{lemma}\label{lem:counts}\leavevmode
\begin{enumerate}
\item For $\pi\in\Ptwo$ and $x\in\F_8^*\setminus\{1\}$, exactly $7$ pairs $\pi'\in\Ptwo$ disjoint from $\pi$ have
$\chi(\pi,\pi')\in\{x,x^{-1}\}$.
\item For $\pi\in\Ptwo$, exactly $7$ elements $Y\in\Eset$ have $\chi(\pi,Y)\in\{\zeta,\zeta^2\}$; for $Y\in\Eset$,
exactly $9$ pairs $\pi\in\Ptwo$ have this property.
\end{enumerate}
\end{lemma}

\begin{proof}
$\SL(2,8)$ is $2$-transitive on $\Pone$ and preserves $\chi$, so we may take $\pi=\{0,\infty\}$ with $0=\langle(0,1)\rangle$,
$\infty=\langle(1,0)\rangle$. For a point $\langle(a,1)\rangle$ we have $[0,a]=a$ and $[\infty,a]=1$. (1) For
$\pi'=\{a,b\}\subset\F_8^*$, $\chi(\pi,\pi')=a/b$, and the unordered pairs $\{a,b\}$ with $\{a/b,b/a\}=\{x,x^{-1}\}$ are
the $7$ pairs $\{a,a/x\}$ (note $x\ne x^{-1}$). (2) For $Y=\{\langle(\varepsilon,1)\rangle,\langle(\varepsilon^8,1)\rangle\}$,
$\chi(\pi,Y)=\varepsilon/\varepsilon^8=\varepsilon^{-7}$. This is a primitive cube root of unity iff the order of
$\varepsilon$ divides $21$ but not $7$. There are $21-7=14$ such $\varepsilon$, none in $\F_8$, closed under $\sigma$;
they form $7$ elements of $\Eset$. The number of such $\pi$ is the same for every $Y\in\Eset$, since $\SL(2,8)$ is
transitive on $\Eset$ (Proposition~\ref{prop:inv}(3), whose proof does not use this lemma) and preserves $\chi$; double
counting, $36\cdot7=28\cdot9$, gives $9$.
\end{proof}

\subsection{\texorpdfstring{The graphs on $232$, $261$ and $280$ vertices}{The graphs on 232, 261 and 280 vertices}}\label{sec:pg18}

Vertices of the form $(X,c)$ carry a \emph{label} $c\in\F_8^*$. For two labelled vertices $(X,c)$, $(X',c')$ the
\emph{quotient rule} uses $d=c'/c$ and the \emph{product rule} uses $d=c'c$; in both cases $d$ is compared with
$\chi(X,X')^{\pm1}$, so by Lemma~\ref{lem:cr}(1) the conditions below are symmetric in the two vertices (for the
quotient rule, swapping the vertices replaces $d$ by $d^{-1}$).

\begin{construction}\label{con:pg18}
Let $\star\in\{Q,P\}$ select the quotient rule ($Q$) or the product rule ($P$).
\begin{enumerate}
\item $\Gamma^\star_{261}$ has vertex set $(\Ptwo\times\F_8^*)\cup\Pone$, $252+9$ vertices.
\begin{itemize}
\item $(\pi,c)\sim(\pi,c')$ for $c\neq c'$: the $7$ labelled copies of a pair form a clique.
\item For $|\pi\cap\pi'|=1$: $(\pi,c)\sim(\pi',c')$ iff $d=1$.
\item For $\pi\cap\pi'=\emptyset$: $(\pi,c)\sim(\pi',c')$ iff $d\in\{\chi(\pi,\pi'),\chi(\pi,\pi')^{-1}\}$.
\item $(\pi,c)\sim p$ iff $p\in\pi$; the $9$ points form a clique.
\end{itemize}
\item $\Gamma^\star_{280}$ has vertex set $(\Ptwo\times\F_8^*)\cup\Eset$, $252+28$ vertices.
\begin{itemize}
\item Two copies of the same pair are not adjacent.
\item For $|\pi\cap\pi'|=1$ and for $\pi\cap\pi'=\emptyset$: as in (1).
\item $(\pi,c)\sim Y$ iff $\chi(\pi,Y)\in\{\zeta,\zeta^2\}$; $\Eset$ is a coclique.
\end{itemize}
\item $\Gamma_{232}=\Gamma^Q_{232}$ has vertex set $(\Eset\times\F_8^*)\cup\Ptwo$, $196+36$ vertices.
\begin{itemize}
\item $(Y,c)\sim(Y',c')$ iff $Y\neq Y'$ and $c'/c\in\{\chi(Y,Y'),\chi(Y,Y')^{-1}\}$.
\item $(Y,c)\sim\pi$ iff $\chi(\pi,Y)\in\{\zeta,\zeta^2\}$.
\item $\pi\sim\pi'$ iff $|\pi\cap\pi'|=1$; on $\Ptwo$ this is the triangular graph $T(9)$.
\end{itemize}
\end{enumerate}
\end{construction}

The product rule in (3) does not give a strongly regular graph (it has two values of $\lambda$ and of $\mu$;
Section~\ref{sec:search}).
The choice of $\omega$, $\zeta$ and of the model of $\F_{64}$ does not matter: any two choices differ by a field
isomorphism, which maps one graph onto the other. Replacing $\chi^{\pm1}$ by $\chi^{\pm2}$ in the rules gives isomorphic
graphs: the map $(X,c)\mapsto(X,c^2)$ squares $d$ and leaves $\chi$ unchanged, so it maps the graph with exponent
$\pm1$ onto the graph with exponent $\pm2$, and likewise for every exponent $\pm m$ with $7\nmid m$. The exponent $2$
was also checked by computer. Section~\ref{sec:hits} shows that the exponents $\pm1$, $\pm2$, $\pm3$ account exactly for
the multiplicities of the fusions found.

\begin{proposition}\label{prop:inv}\leavevmode
\begin{enumerate}
\item $\Gamma^\star_{261}$ is $64$-regular, and $\Gamma^\star_{280}$ and $\Gamma_{232}$ are $63$-regular.
\item Let $\SL(2,8)$ act on points (and so on $\Ptwo$, $\Eset$), $t$ on labels by $c\mapsto\omega c$, $\phi$ by the
Frobenius map on coordinates and $c\mapsto c^2$, and $\iota$ by $c\mapsto c^{-1}$. These generate a group
$\Gamma_8=(\SL(2,8)\times\langle t\rangle)\rtimes(\langle\phi\rangle\times\langle\iota\rangle)$ of order
$504\cdot7\cdot3\cdot2=21168$, which acts faithfully on each vertex set and preserves the graphs $\Gamma^Q_{261}$,
$\Gamma^Q_{280}$ and $\Gamma_{232}$. Its subgroup $\langle\SL(2,8),\phi,\iota\rangle\cong C_2\times\PGaL(2,8)$, of order
$3024$, preserves $\Gamma^P_{261}$ and $\Gamma^P_{280}$.
\item The orbits of $\Gamma_8$ are $\Ptwo\times\F_8^*$ and $\Pone$, resp.\ $\Eset$, resp.\ $\Eset\times\F_8^*$ and $\Ptwo$.
The orbits of $C_2\times\PGaL(2,8)$ on $\Ptwo\times\F_8^*$ are $\Ptwo\times\{1\}$ ($36$) and
$\Ptwo\times(\F_8^*\setminus\{1\})$ ($216$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1) In $\Gamma^\star_{261}$ a vertex $(\pi,c)$ has $6$ neighbours among the copies of $\pi$, one neighbour among the
copies of each of the $14$ pairs meeting $\pi$ in a point, two among the copies of each of the $21$ pairs disjoint from
$\pi$ (Lemma~\ref{lem:cr}(2): $\chi\ne\chi^{-1}$), and the $2$ points of $\pi$: $6+14+42+2=64$. A point has $8$ point
neighbours and the $8\cdot7=56$ copies of the pairs through it. In $\Gamma^\star_{280}$ a vertex $(\pi,c)$ has
$14+42+7=63$ neighbours (Lemma~\ref{lem:counts}(2)), and $Y\in\Eset$ has the $7$ copies of each of $9$ pairs. In
$\Gamma_{232}$, $(Y,c)$ has two neighbours among the copies of each of the other $27$ elements of $\Eset$ and $9$
neighbours in $\Ptwo$; a pair has $14$ neighbours in $T(9)$ and $7\cdot7=49$ in $\Eset\times\F_8^*$.

(2) The adjacency conditions involve only intersection sizes, the cross ratio, membership in $\{\zeta,\zeta^2\}$ and $d$.
$\SL(2,8)$ fixes labels and preserves $\chi$ (Lemma~\ref{lem:cr}(4)); it commutes with $\sigma$, so it permutes $\Eset$.
$t$ fixes $d=c'/c$. $\phi$ squares $\chi$ and $d$, and preserves $\{\zeta,\zeta^2\}$; it commutes with $\sigma$, so it
permutes $\Eset$. $\iota$ inverts $d$ under both rules. So $\Gamma_8$ preserves the quotient graphs, and
$\langle\SL(2,8),\phi,\iota\rangle$ preserves the product graphs ($t$ multiplies $d=cc'$ by $\omega^2$ and is not used).

\emph{$\phi$ has order $3$ on the vertices.} $\phi^3$ is $x\mapsto x^8$ on coordinates, i.e.\ $\sigma$; it fixes every point of
$\Pone$ (hence every member of $\Ptwo$), maps each member $\{e,e^\sigma\}$ of $\Eset$ to itself, and fixes every label
($c^8=c$ for $c\in\F_8^*$). So $\phi^3$ acts trivially on each vertex set, while $\phi$ itself moves labels
($\omega\mapsto\omega^2$).

\emph{The order of $\Gamma_8$.} Every generator maps a labelled vertex $(X,c)$ to $(\bar\gamma X,\hat\gamma c)$ and an
unlabelled vertex $X$ to $\bar\gamma X$, where $\bar\gamma$ is the induced permutation of $\Pone$ (and so of $\Ptwo$ and
$\Eset$) and $\hat\gamma$ that of the labels. On $\Pone$ the generators induce $\PSL(2,8)$ and the Frobenius map, which
generate $\PGaL(2,8)$ ($t$ and $\iota$ act trivially). On the exponents $e$ of labels $c=\omega^e$, the maps $t$, $\phi$,
$\iota$ act as $e\mapsto e+1$, $e\mapsto2e$, $e\mapsto-e$, and $\SL(2,8)$ acts trivially; these generate
$\mathrm{AGL}(1,7)$, of order $42$. So $\gamma\mapsto(\bar\gamma,\hat\gamma)$ is a homomorphism of $\Gamma_8$ into
$\PGaL(2,8)\times\mathrm{AGL}(1,7)$, and it is injective, since an element with $\bar\gamma=1$ and $\hat\gamma=1$ fixes
every vertex. Let $\epsilon_1\colon\PGaL(2,8)\to\PGaL(2,8)/\PSL(2,8)\cong C_3$ and
$\epsilon_2\colon\mathrm{AGL}(1,7)\to(\Z/7)^*/\{\pm1\}\cong C_3$ (the class of the linear part), identified so that the
Frobenius map and multiplication by $2$ go to the same generator. Each generator lies in the fibre product
$F=\{(x,y):\epsilon_1(x)=\epsilon_2(y)\}$, of order $1512\cdot42/3=21168$. Conversely the image contains
$\PSL(2,8)\times1$ (from $\SL(2,8)\cong\PSL(2,8)$), $1\times\langle e\mapsto e+1,\ e\mapsto-e\rangle\cong1\times D_{14}$,
and the element $(\text{Frobenius},\,e\mapsto2e)$, which maps onto a generator of $F/(\PSL(2,8)\times D_{14})\cong C_3$;
so the image is $F$ and $|\Gamma_8|=504\cdot7\cdot3\cdot2=21168$. The action on each vertex set is faithful: an element
acting trivially fixes every label, so $\hat\gamma=1$, and fixes every member of $\Ptwo$ (resp.\ $\Eset$), so $\bar\gamma$
lies in the kernel of the action of $\PGaL(2,8)$ on $\Ptwo$ (resp.\ $\Eset$). That kernel is trivial: on $\Ptwo$ because a
point is the intersection of two pairs; on $\Eset$ because the kernel is a normal subgroup meeting the simple group
$\PSL(2,8)$ trivially ($\PSL(2,8)$ moves elements of $\Eset$), hence it centralises $\PSL(2,8)$, whose centraliser in
$\PGaL(2,8)$ is trivial. The same argument with $\hat\gamma$ restricted to $\langle e\mapsto2e,\,e\mapsto-e\rangle$ gives
$|\langle\SL(2,8),\phi,\iota\rangle|=504\cdot3\cdot2=3024$. In this group $\iota$ is central, $\langle\SL(2,8),\phi\rangle
\cong\PGaL(2,8)$, and $\iota\notin\langle\SL(2,8),\phi\rangle$ (the elements of $\langle\SL(2,8),\phi\rangle$ that fix every
point have $\epsilon_1=1$, hence lie in $\SL(2,8)$, which fixes every label), so the group is $C_2\times\PGaL(2,8)$.

(3) $\SL(2,8)$ is transitive on $\Ptwo$ (it is $3$-transitive on $\Pone$) and on $\PG(1,64)\setminus\PG(1,8)$ (a point
stabiliser is a non-split torus $C_9$, of index $56$), hence on $\Eset$; $t$ is transitive on labels. For the product graphs the label $1$ is fixed by $\phi$ and $\iota$, and $\langle\phi,\iota\rangle$ is transitive
on $\F_8^*\setminus\{1\}$.
\end{proof}

For $\Gamma^\star_{261}$ we can check the rows of the points by hand.

\begin{proposition}\label{prop:points261}
In $\Gamma^\star_{261}$, $\star\in\{Q,P\}$, two adjacent vertices of which at least one is a point have exactly $14$
common neighbours, and a point and a non-adjacent vertex have exactly $16$. The local graph of a point in
$\Gamma^Q_{261}$ is the $8\times8$ rook's graph $L_2(8)$, an $\srg(64,14,6,2)$.
\end{proposition}

\begin{proof}
Two points $p,p'$: the other $7$ points and the $7$ copies of $\{p,p'\}$. A point $p$ and $(\pi,c)$ with $p\in\pi$: the
other point of $\pi$, the other $6$ copies of $\pi$, and for each of the $7$ pairs $\pi'\ni p$, $\pi'\neq\pi$, the unique
copy $(\pi',c')$ with $d=1$. A point $p$ and $(\pi,c)$ with $p\notin\pi$: the $2$ points of $\pi$; the $2$ pairs $\{p,a\}$,
$a\in\pi$, with one copy each; and the $6$ pairs $\{p,b\}$, $b\notin\pi$, disjoint from $\pi$, with two copies each:
$2+2+12=16$. Under the quotient rule, $(\{p,a\},c)\sim(\{p,b\},c')$ for $a\ne b$ iff $c=c'$. So the $64$ neighbours of
$p$ form an $8\times8$ array with rows indexed by $a\in\Pone\setminus\{p\}$ (row $a$: the point $a$ and the $7$ copies
of $\{p,a\}$) and columns indexed by $\F_8^*\cup\{\text{point}\}$, and two neighbours are adjacent iff they share a row
or a column.
\end{proof}

\begin{computation}\label{comp:pg18}
The five graphs of Construction~\ref{con:pg18} with $\star$ as stated are strongly regular, with parameters
$(261,64,14,16)$, $(280,63,14,14)$ and $(232,63,14,18)$. By Proposition~\ref{prop:inv} it suffices to compute the
rows of $A^2$ for one vertex in each orbit of the group of Proposition~\ref{prop:inv}(3) (two or three vertices,
plus one per label class for the product graphs); we have also computed the full matrices $A^2$ with exact integer
arithmetic, with several independent programs (Section~\ref{sec:verify}). The product rule on $(\Eset\times\F_8^*)\cup
\Ptwo$ is $63$-regular with $\lambda\in\{14,18\}$, hence not strongly regular.
\end{computation}

\begin{remark}
Several cliques and cocliques can be read off. In both $\Gamma^\star_{261}$ the $9$ points, and the $7$ copies of a pair
together with its $2$ points, are cliques of size $9=1-k/s$, i.e.\ Delsarte cliques; in $\Gamma^Q_{261}$ so is a point
$p$ together with the $8$ copies $(\{p,a\},c)$ with one fixed label $c$ (a column of the grid of
Proposition~\ref{prop:points261}). In $\Gamma^\star_{280}$ the set $\Eset$ is a coclique of size $28=v(-s)/(k-s)$, a
Hoffman coclique. In $\Gamma_{232}$ the $8$ pairs through a point form a Delsarte $8$-clique of $T(9)$.
\end{remark}

\subsection{\texorpdfstring{The first graph on $160$ vertices: a grid and flags}{The first graph on 160 vertices: a grid and flags}}\label{sec:160}

Let $R=\{1,2,3,4\}$ and consider the $16$ cells $(i,j)\in R\times R$ of a $4\times4$ grid. Two distinct cells are
\emph{collinear} if they share a row or a column. For an even permutation $s\in A_4$ the \emph{transversal}
$T_s=\{(j,s(j)):j\in R\}$ is a set of four pairwise non-collinear cells; there are $12$ even transversals. A \emph{flag}
is a pair $(T,f)$ with $T$ an even transversal and $f\in T$; there are $48$ flags.

\begin{construction}\label{con:160}
$\Gamma^{(1)}_{160}$ has as vertices the $16$ cells and the $144$ triples $(T,f,z)$ with $(T,f)$ a flag and
$z\in\Z/3$. Cells are pairwise non-adjacent. A cell $x$ is adjacent to $(T,f,z)$ iff $x\notin T$ and $x$ is not
collinear with $f$. For two triples $(T,f,z)$, $(T',f',z')$ put $\delta=z'-z$. They are adjacent in exactly the following
cases:
\begin{enumerate}
\item $|T\cap T'|=1$, $f\neq f'$, $f$ and $f'$ collinear, $f\notin T'$, $f'\notin T$, and $\delta=0$;
\item $|T\cap T'|=1$, $f\neq f'$ not collinear, $f\notin T'$, $f'\notin T$, and $\delta\neq0$;
\item $|T\cap T'|=1$, $f\neq f'$ not collinear, and exactly one of $f\in T'$, $f'\in T$ holds. Order the two triples so
that $f\in T'$ and $f'\notin T$; then they are adjacent iff $\delta=z'-z=2$. Equivalently, for the ordering with
$f\notin T'$ and $f'\in T$, they are adjacent iff $\delta=1$;
\item $T\cap T'=\emptyset$, $f$ and $f'$ collinear, and $\delta\neq0$.
\end{enumerate}
All other pairs of triples are non-adjacent; in particular two triples with $T=T'$, or with $|T\cap T'|=1$ and $f=f'$
(the common cell), are non-adjacent.
\end{construction}

Two even transversals meet in $4$, $1$ or $0$ cells, since a non-trivial element of $A_4$ fixes one point or none. If
$|T\cap T'|=1$ and $f\neq f'$, then $f\in T'$ and $f'\in T$ cannot both hold (the two transversals would share $f$ and
$f'$), so (2) and (3) cover all non-collinear $f\ne f'$. The rule is symmetric: exchanging the two triples negates
$\delta$ and exchanges the two memberships, so the two formulations of (3) describe the same unordered pairs. Exchanging
the values $2$ and $1$ in (3) gives an isomorphic graph: it is the image under $z\mapsto-z$, which negates $\delta$
and preserves (1), (2) and (4). A cell lies on
$3$ even transversals. So $9$ even transversals avoid a given cell $x$; each of them meets the row and the column of
$x$ in two different cells, so it has exactly $2$ cells not collinear with $x$, and $x$ has $9\cdot2\cdot3=54$
neighbours. The cells form a coclique of size
$16$, which is the Hoffman bound.

Let $W\le S_4\wr S_2$ be the group of maps $(i,j)\mapsto(i^a,j^b)$ with $a,b\in S_4$ of the same sign, together with the
transposition $\tau\colon(i,j)\mapsto(j,i)$; $|W|=2\cdot24\cdot24/2=576$. On flags, $(a,b)$ maps $(T_s,(i,s(i)))$ to
$(T_{a^{-1}sb},(i^a,i^{sb}))$ (the sign of $a^{-1}sb$ is that of $s$), and $\tau$ maps it to $(T_{s^{-1}},(s(i),i))$. Let
$C_3$ act by $z\mapsto z+1$ on triples and trivially on cells.

\begin{proposition}\label{prop:160}
$W\times C_3$, of order $1728$, acts on $\Gamma^{(1)}_{160}$ as a group of automorphisms with the two orbits ``cells''
($16$) and ``triples'' ($144$). $W$ is isomorphic to the group $2^4{:}(S_3\times S_3)$ of TomLib, and acts primitively
with rank $3$ on the cells, with cell stabiliser $S_3\times S_3$.
\end{proposition}

\begin{proof}
The rule uses only incidence, collinearity, intersection sizes and $\delta$, which $W$ preserves ($W$ acts trivially
on $z$), and $\delta$ is invariant under $z\mapsto z+1$. $W$ is transitive on the cells, on the $12$ even
transversals (by $s\mapsto a^{-1}sb$) and on the four cells of a transversal, hence on flags, and $C_3$ is transitive on
$z$. The cell stabiliser has the three orbits ``equal'', ``collinear'' ($6$) and ``non-collinear'' ($9$), so the rank on
cells is $3$. The isomorphism with the TomLib group, the primitivity and the cell stabiliser were checked in GAP
(\code{paper\_grid\_group.g}).
\end{proof}

\begin{computation}\label{comp:160}
$\Gamma^{(1)}_{160}$ is an $\srg(160,54,18,18)$ and $\Aut\Gamma^{(1)}_{160}=W\times C_3$. The rule of
Construction~\ref{con:160} was extracted from the orbital fusion found by the search (Section~\ref{sec:search}) by
computing, for every ordered pair of vertices, the invariants used in the rule: adjacency is a function of these
invariants, with no conflict over all $160\cdot159$ ordered pairs (\code{rules160.g}). The graph built from the rule
alone has the same canonical form as the search hit. The independent audit (Section~\ref{sec:verify}) built the graph
from the rule with both orientations of (3) and obtained the canonical form of the search hit in both cases.
\end{computation}

\subsection{\texorpdfstring{The other two graphs on $160$ vertices}{The other two graphs on 160 vertices}}\label{sec:160bc}
The group $W=2^4{:}(S_3\times S_3)$ (TomLib table \code{2\^{}4:(S3xS3)}) has subgroups $C_6$ (class $25$), $D_{12}$
and $S_3\times S_3$ (class $105$), of indices $96$, $48$ and $16$. There are two classes of subgroups $D_{12}$, numbers
$60$ and $66$, both of index $48$. In the model of Section~\ref{sec:160} the action on the cosets of $S_3\times S_3$ is
the action on the cells. The search action that gave $\Gamma^{(1)}_{160}$ uses three copies of $W/D_{12}$ with $D_{12}$ of
class $60$; the same action with class $66$ gives $\Gamma^{(1)}_{160}$ as well (Table~\ref{tab:fusions}). The subgroup
$C_6$ of class $25$ lies in exactly one conjugate of a $D_{12}$ of class $60$, with index $2$, and in no conjugate of
class $66$; so the action of $W$ on $W/C_6\sqcup W/D_{12}\sqcup W/(S_3\times S_3)$, with $D_{12}$ of class $60$, has a
$96$-point orbit that is a double cover of the $48$-point orbit (\code{c25.log}). On these $96+48+16=160$ points $W$ has
$43$ symmetrised non-diagonal orbitals, and exactly four unions of them are $\srg(160,54,18,18)$. They fall into two
isomorphism classes, $\Gamma^{(2)}_{160}$ and $\Gamma^{(3)}_{160}$, with two fusions each. The automorphism group of
$\Gamma^{(3)}_{160}$ is $W$ itself, with the three orbits $96$, $48$, $16$; that of $\Gamma^{(2)}_{160}$ has order
$1728$, contains $W$ with index $3$, and fuses the orbits of lengths $96$ and $48$.

We have not extracted a prose rule for these two graphs. They are defined as follows, so that they can be rebuilt from
TomLib without our files. Number the $160$ points as in the GAP code below (GAP 4.12.1, TomLib 1.2.11): points $1$--$96$,
$97$--$144$ and $145$--$160$ are the right cosets of the representatives (\code{RepresentativeTom}) of the classes $25$,
$60$ and $105$, each block in the order returned by \code{RightCosets}. A graph is given by a list of representative
pairs and is the union of the orbits of $W$ on unordered pairs of points that contain one of them:
\begin{align*}
\Gamma^{(2)}_{160}:&\ \{1,4\},\{1,6\},\{1,9\},\{1,12\},\{1,97\},\{1,103\},\{1,110\},\{1,147\},\{97,109\},\{97,150\};\\
\Gamma^{(3)}_{160}:&\ \{1,6\},\{1,9\},\{1,12\},\{1,14\},\{1,99\},\{1,103\},\{1,104\},\{1,145\},\{97,109\},\{97,150\}.
\end{align*}
Each list contains one pair from each of the $10$ symmetrised orbitals of the union.
\begin{lstlisting}[language={},numbers=none]
LoadPackage("tomlib");
tom := TableOfMarks("2^4:(S3xS3)");; W := UnderlyingGroup(tom);;
cos := Concatenation(List([25, 60, 105], i -> RightCosets(W, RepresentativeTom(tom, i))));;
P := Group(List(GeneratorsOfGroup(W), g -> PermList(List(cos, c -> Position(cos, c * g)))));;
graph := reps -> Set(Concatenation(List(reps, r -> Orbit(P, Set(r), OnSets))));;
G2 := graph([[1,4],[1,6],[1,9],[1,12],[1,97],[1,103],[1,110],[1,147],[97,109],[97,150]]);;
G3 := graph([[1,6],[1,9],[1,12],[1,14],[1,99],[1,103],[1,104],[1,145],[97,109],[97,150]]);;
\end{lstlisting}
The script \code{paper\_160bc.g} consists of these lines, the two other fusions and a graph6 writer; its outputs have
the canonical forms of \code{G160b.g6} and \code{G160c.g6} and pass the exact check (\code{canon\_160bc.log}). The
graphs were also rebuilt from the orbital lists of the fusion enumeration in Section~\ref{sec:verify}, and the
independent audit rebuilt the action from the TomLib table with its own orbital extractor, enumerated all fusions with
its own solver model, and again found exactly four fusions in two classes, with the canonical forms of
\code{G160b.g6} and \code{G160c.g6}.

\section{The groups}\label{sec:groups}

\subsection{\texorpdfstring{$\PGaL(2,8)$ and $\Gamma_8$}{PGammaL(2,8) and Gamma8}}
TomLib contains the table of marks of $G=L_2(8){:}3\times2=C_2\times\PGaL(2,8)$, of order $3024$; in this section $G$
always denotes this group. Its central
involution generates the factor $C_2$; in the model of Section~\ref{sec:pg18} it is $\iota$. The subgroups that occur
are listed in Table~\ref{tab:tomlib} (\code{groups.log}). The point stabiliser $C_2\times\mathrm{A\Gamma L}(1,8)$ gives
$\Pone$, the normalisers of the split and non-split tori give $\Ptwo$ and $\Eset$ (each element of $\Eset$ is the pair
of fixed points in $\PG(1,64)$ of a Sylow $3$-subgroup $C_9$ of $\PSL(2,8)$, a non-split torus), and the dihedral subgroups $D_{14}$ and $D_{18}$ of $\PSL(2,8)$, which do not contain the
centre, give $6$ copies of $\Ptwo$ resp.\ $\Eset$, permuted regularly by $G/\PSL(2,8)\cong C_6$.

\begin{table}[ht]
\caption{Subgroups of $G=C_2\times\PGaL(2,8)$ (TomLib table \code{L2(8):3x2}) used by the actions, and the coset
spaces. ``$Z$'' is the centre of $G$.}\label{tab:tomlib}
\centering\small
\begin{tabular}{@{}rllrl@{}}
\toprule
class & $H$ & remark & index & $G/H$\\
\midrule
$57$ & $C_2\times\mathrm{A\Gamma L}(1,8)$ & point stabiliser & $9$ & $\Pone$ ($Z$ acts trivially)\\
$53$ & $C_2\times(C_7{:}C_6)$ & normaliser of a split torus & $36$ & $\Ptwo$\\
$54$ & $C_2\times(C_9{:}C_6)$ & normaliser of a non-split torus & $28$ & $\Eset$\\
$27$ & $D_{14}\le\PSL(2,8)$ & $Z\not\le H$; in class $53$ & $216$ & $C_6\times\Ptwo$\\
$31$ & $D_{18}\le\PSL(2,8)$ & $Z\not\le H$; in class $54$ & $168$ & $C_6\times\Eset$\\
\bottomrule
\end{tabular}
\end{table}

The three actions of $G$ found by the search are on $G/H_{31}\sqcup G/H_{53}\sqcup G/H_{54}$ ($168+36+28=232$),
$G/H_{27}\sqcup G/H_{53}\sqcup G/H_{57}$ ($216+36+9=261$) and $G/H_{27}\sqcup G/H_{53}\sqcup G/H_{54}$
($216+36+28=280$). Identify the $1+6$ copies of $\Ptwo$ (or $\Eset$) with $\Ptwo\times\F_8^*$ (or $\Eset\times\F_8^*$): the
copy with label $1$ is the orbit $G/H_{53}$ (or $G/H_{54}$), and the six copies with labels $c\neq1$ are permuted by
$G/\PSL(2,8)\cong C_6$ as $\phi$ and $\iota$ permute $\F_8^*\setminus\{1\}$. This gives the subgroup
$\langle\SL(2,8),\phi,\iota\rangle$ of $\Gamma_8$ of Proposition~\ref{prop:inv}; the label shift $t$ is the extra
symmetry that fuses the orbit of label $1$ with the six others. A fusion search on $\Gamma_8$ and on this subgroup in the
explicit model (\code{gamma\_family.g}) re-finds all five classes with the same canonical forms.

\subsection{Automorphism groups}\label{sec:aut}
The orders of the automorphism groups were computed with \code{dreadnaut} \cite{nauty}; the generators were checked
to be automorphisms in GAP, which also computed the structure (\code{aut\_struct.log}, \code{aut\_struct\_160bc.log}).

\emph{The quotient graphs.} $|\Aut\Gamma_{232}|=|\Aut\Gamma^Q_{261}|=|\Aut\Gamma^Q_{280}|=21168=|\Gamma_8|$. Since
$\Gamma_8\le\Aut$ (Proposition~\ref{prop:inv}(2), which also proves $|\Gamma_8|=21168$), $\Aut=\Gamma_8$ for all three.
As a further check, the audit built $\Gamma_8$ from independently written generators and verified in GAP that it is
isomorphic to $\Aut\Gamma^Q_{261}$. GAP gives the structure
$C_7{:}(C_2\times(\PSL(2,8){:}C_3))$, derived subgroup $\GL(2,8)\cong\SL(2,8)\times C_7$ and trivial centre; the three
groups are isomorphic, as they must be. Abstractly $\Aut\cong\GL(2,8)\rtimes C_6$, where $C_6$ is generated by the field
automorphism and by the inversion of the scalars; in our model the scalars $C_7$ act on labels, not on points.

\emph{The product graphs.} $|\Aut\Gamma^P_{261}|=|\Aut\Gamma^P_{280}|=3024$, so $\Aut=C_2\times\PGaL(2,8)$, the TomLib
group itself (again because this group, of order $3024$ by Proposition~\ref{prop:inv}(2), is contained in $\Aut$).

\emph{The graphs on $160$ vertices.} $\Aut\Gamma^{(1)}_{160}=W\times C_3\cong C_3\times2^4{:}(S_3\times S_3)$ with centre
$C_3$, acting with rank $3$ on the cells (unfaithfully: the $C_3$ fixes every cell). $\Aut\Gamma^{(2)}_{160}$ has
order $1728$ and structure $C_3{:}(2^4{:}(S_3\times S_3))$ with trivial centre; it is not isomorphic to
$\Aut\Gamma^{(1)}_{160}$ (GAP's \code{IsomorphismGroups}). $\Aut\Gamma^{(3)}_{160}\cong2^4{:}(S_3\times S_3)$, of
order $576$.

Table~\ref{tab:suborbits} lists the vertex stabilisers.

\begin{table}[ht]
\caption{Vertex stabilisers in $\Aut$ and the rank of $\Aut$ on each of its vertex orbits.}\label{tab:suborbits}
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
graph & orbit: stabiliser (rank of $\Aut$ on the orbit)\\
\midrule
$\Gamma^{(1)}_{160}$ & $144$: $D_{12}$ ($27$); \ $16$: $C_3\times S_3\times S_3$ ($3$)\\
$\Gamma^{(2)}_{160}$ & $144$: $D_{12}$ ($19$); \ $16$: $((C_3\times C_3){:}C_2)\times S_3$ ($3$)\\
$\Gamma^{(3)}_{160}$ & $96$: $C_6$ ($20$); \ $48$: $D_{12}$ ($9$); \ $16$: $S_3\times S_3$ ($3$)\\
$\Gamma_{232}$ & $196$: $C_2\times(C_9{:}C_6)$ ($6$); \ $36$: $(C_7\times C_7){:}(C_6\times C_2)$ ($3$)\\
$\Gamma^{P}_{261}$ & $216$: $D_{14}$ ($30$); \ $36$: $C_2\times(C_7{:}C_6)$ ($3$); \ $9$: $C_2\times\mathrm{A\Gamma L}(1,8)$ ($2$)\\
$\Gamma^{Q}_{261}$ & $252$: $C_2\times(C_7{:}C_6)$ ($8$); \ $9$: $(((C_2^3){:}C_7)\times D_{14}){:}C_3$ ($2$)\\
$\Gamma^{P}_{280}$ & $216$: $D_{14}$ ($30$); \ $36$: $C_2\times(C_7{:}C_6)$ ($3$); \ $28$: $C_2\times(C_9{:}C_6)$ ($2$)\\
$\Gamma^{Q}_{280}$ & $252$: $C_2\times(C_7{:}C_6)$ ($8$); \ $28$: $C_7{:}(C_2\times(C_9{:}C_6))$ ($2$)\\
\bottomrule
\end{tabular}
\end{table}

\section{Structure}\label{sec:structure}

Table~\ref{tab:props} collects invariants that separate the graphs and decide geometricity. All entries are computer
results (\code{structure.py}, \code{pranks.g}, \code{geom.py}, \code{geom\_check2.py}, \code{set\_orbits.g}). The
independent audit recomputed every entry with its own programs (\code{b4\_invariants.py}, \code{cliques.c}) and found
the same values; it also supplied the complete count $0$ for the Hoffman cocliques of $\Gamma^P_{261}$ and the complete
counts $37$ and $289$ for the two $280$ graphs. The referee's enumerator reproduced all coclique counts once more.

\begin{table}[ht]
\caption{Invariants. $\mathrm{rk}_2(M)$ is the rank of $M$ over $\F_2$. For $(160,54,18,18)$ and $(261,64,14,16)$ we have
$A^2\equiv0$, for $(232,63,14,18)$ and $(280,63,14,14)$ we have $A^2\equiv I\pmod 2$, so in each row one of $A$, $A+I$ is
invertible over $\F_2$ (it squares to $I$) and the other carries the information. $\mathrm{rk}_3$ resp.\ $\mathrm{rk}_7$ is
the rank of $A-rI$ over $\F_3$ resp.\ $\F_7$ (equal to that of $A-sI$ when $p\mid r-s$). ``Del.'' is the number of
Delsarte cliques, with its decomposition into $\Aut$-orbits; ``Hoff.'' the number of Hoffman cocliques, with the number
of $\Aut$-orbits or their lengths (all counts complete). ``loc.'' lists
the number of distinct eigenvalues of the local graph of a vertex in each $\Aut$-orbit, in the order of
Table~\ref{tab:graphs}.}\label{tab:props}
\centering\small
\begin{tabular}{@{}lrrrlll@{}}
\toprule
graph & $\mathrm{rk}_2(A)$ & $\mathrm{rk}_2(A{+}I)$ & $\mathrm{rk}_3$/$\mathrm{rk}_7$ & Del. & Hoff. & loc.\\
\midrule
$\Gamma^{(1)}_{160}$ & $54$ & $160$ & $\mathrm{rk}_3=60$ & $0$ & $158$ ($7$ orbits) & $34$, $10$\\
$\Gamma^{(2)}_{160}$ & $34$ & $160$ & $\mathrm{rk}_3=60$ & $0$ & $242$ ($10$ orbits) & $36$, $6$\\
$\Gamma^{(3)}_{160}$ & $44$ & $160$ & $\mathrm{rk}_3=60$ & $0$ & $186$ ($12$ orbits) & $36$, $36$, $18$\\
$\Gamma_{232}$ & $232$ & $64$ & $\mathrm{rk}_7=59$ & $513=504+9$ & $0$ & $6$, $5$\\
$\Gamma^{P}_{261}$ & $116$ & $261$ & $\mathrm{rk}_7=87$ & $46=36+9+1$ & $0$ & $40$, $15$, $5$\\
$\Gamma^{Q}_{261}$ & $44$ & $261$ & $\mathrm{rk}_7=87$ & $100=63+36+1$ & $252=126+126$ & $14$, $3$\\
$\Gamma^{P}_{280}$ & $280$ & $136$ & $\mathrm{rk}_7=88$ & $0$ & $37=36+1$ & $36$, $12$, $12$\\
$\Gamma^{Q}_{280}$ & $280$ & $64$ & $\mathrm{rk}_7=88$ & $0$ & $289=126{+}126{+}36{+}1$ & $14$, $8$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Delsarte cliques and geometricity}
The Delsarte cliques were enumerated completely: every clique of size $c=1-k/s$ is an edge $\{u,w\}$ together with a
$(c-2)$-clique in the common neighbourhood of $u$ and $w$, and \code{geom.py} lists all of them and checks that no clique
of size $c+1$ exists. Whether a subfamily partitions the edges was decided twice, by CP-SAT (\code{geom.py}) and by an
exact-cover search with Knuth's Algorithm~X (\code{geom\_check2.py}). The results:
\begin{itemize}
\item $\Gamma^{(i)}_{160}$, $\Gamma^P_{280}$, $\Gamma^Q_{280}$ (Delsarte bound $10$) have no clique of size $10$ at all.
So no edge lies in a Delsarte clique, and none of these graphs is geometric. For the $160$ graphs this also follows from
the non-existence of $\mathrm{pg}(9,5,3)$.
\item $\Gamma^P_{261}$ has $46$ cliques of size $9$: the $9$ points; the $36$ sets ``$7$ copies of a pair and its $2$
points''; and $9$ sets ``a point $p$ and the $8$ pairs $(\{p,a\},1)$''. $\Gamma^Q_{261}$ has $100$ cliques of size $9$: the
$9$ points; the $36$ sets ``$7$ copies of a pair and its $2$ points''; and the $63$ columns ``a point $p$ and the $8$
pairs $(\{p,a\},c)$'' of Proposition~\ref{prop:points261}. A $\mathrm{pg}(8,7,2)$ on $261$ points has $261\cdot8/9=232$
lines, all of them Delsarte cliques of its collinearity graph. Since $46<232$ and $100<232$, neither graph is geometric.
(Equivalently, $6804$ resp.\ $5292$ of the $8352$ edges lie in no Delsarte clique.)
\item $\Gamma_{232}$ has $513$ cliques of size $8$, in two $\Aut$-orbits: the $9$ ``stars'' of $T(9)$ (the $8$ pairs
through a point) and $504$ cliques consisting of $7$ vertices of $\Eset\times\F_8^*$ and one pair, with setwise
stabiliser $C_7{:}C_6$. Together they cover every edge: $252$ edges once and $7056$ twice. This alone does not exclude a
partition: a $\mathrm{pg}(7,8,2)$ would need $232\cdot9/8=261$ of the cliques partitioning the $7308$ edges, and such a
subfamily must contain the unique clique through each of the $252$ edges covered once, but the counts do not decide
whether the remaining edges can be covered exactly once. This was decided by the exact-cover searches: CP-SAT
(\code{geom.py}) and Algorithm~X (\code{geom\_check2.py}), both run to completion, and independently the audit's CP-SAT
model, all report \code{INFEASIBLE}, i.e.\ no subfamily of the $513$ cliques partitions the edge set. So $\Gamma_{232}$ is
not geometric.
\end{itemize}
The same programs, run on the collinearity graphs of $\mathrm{GQ}(2,2)$, $\mathrm{GQ}(2,4)$ and on the lattice graph
$L_2(5)$, find the lines and the partition (\code{geom\_controls.log}). For $(160,54,18,18)$ the conclusion was
forced, since $\mathrm{pg}(9,5,3)$ does not exist \cite{BrouwerTable}. The graphs therefore do not decide the existence
of $\mathrm{pg}(7,8,2)$, $\mathrm{pg}(8,7,2)$ and $\mathrm{pg}(9,6,2)$.

\subsection{Hoffman cocliques}
In $\Gamma^{(i)}_{160}$ the cells, and in $\Gamma^\star_{280}$ the set $\Eset$, are Hoffman cocliques by construction.
The Hoffman cocliques were enumerated with CP-SAT \cite{ORTools} in all-solutions mode, with a limit of $1800$\,s per
graph. The model asks for a coclique of size $h=v(-s)/(k-s)$ in which every outside vertex has exactly $kh/(v-h)$
neighbours, a condition every Hoffman coclique satisfies (\code{structure.py}):
\begin{itemize}
\item for $\Gamma^{(1)}_{160}$, $\Gamma^{(2)}_{160}$, $\Gamma^{(3)}_{160}$ and $\Gamma^Q_{261}$ the enumeration finished
(status \code{OPTIMAL}) with $158$, $242$, $186$ and $252$ cocliques;
\item for $\Gamma_{232}$ the model is \code{INFEASIBLE}: $\Gamma_{232}$ has no coclique of size $29$;
\item for $\Gamma^P_{261}$ CP-SAT returned \code{UNKNOWN} after $1800$\,s, without finding a coclique of size $29$. The
independent audit decided this case with its own branch-and-bound enumerator (\code{cliques.c}, which prunes with the
Hoffman neighbour count): the search finished completely, after $1\,552\,209$ nodes, with no coclique of size $29$
(\code{out/\brk audit\_twoorbit8\_fable/\brk cocl\_more.log}). The same program reproduces the complete counts $158$, $242$,
$186$, $252$ and $0$ above. So $\Gamma^P_{261}$ has no Hoffman coclique;
\item for $\Gamma^P_{280}$ and $\Gamma^Q_{280}$ CP-SAT did not finish within $1800$\,s (status \code{FEASIBLE}, $25$
resp.\ $47$ cocliques listed). The audit's enumerator finished both cases completely ($8\,431\,987$ resp.\
$12\,635\,254$ nodes, \code{cocl\_more.log}): $\Gamma^P_{280}$ has exactly $37$ and $\Gamma^Q_{280}$ exactly $289$ Hoffman
cocliques. Under $\Aut$ they form the orbits $36+1$ resp.\ $126+126+36+1$ (\code{cocl280\_orbits.g}, on the complete
lists); the orbit of length $1$ is $\{\Eset\}$ in both graphs.
\end{itemize}
The referee's own enumerator, a third program, reproduced all these counts completely: $158$, $242$, $186$, $0$, $0$,
$252$, $37$ and $289$ for $\Gamma^{(1)}_{160}$, $\Gamma^{(2)}_{160}$, $\Gamma^{(3)}_{160}$, $\Gamma_{232}$, $\Gamma^P_{261}$,
$\Gamma^Q_{261}$, $\Gamma^P_{280}$, $\Gamma^Q_{280}$.

In $\Gamma^Q_{261}$ each of the $252$ cocliques contains exactly one point and $28$ labelled pairs, one on each pair
avoiding that point. By hand: the points form a clique, so a Hoffman coclique $S$ contains at most one point. If it
contains none, each of the $9$ points has exactly $kh/(v-h)=64\cdot29/232=8$ neighbours in $S$, but each of the $29$
labelled vertices of $S$ is adjacent to only $2$ points, and $2\cdot29=58<72$. If $S$ contains the point $p$, its $28$
labelled vertices are non-adjacent to $p$, so they lie on the $28$ pairs avoiding $p$, and at most one on each pair,
since the copies of a pair form a clique.

\subsection{Local graphs}
The local graph of a vertex $x$ (the subgraph induced on its neighbours) is $\lambda$-regular. In $\Gamma^Q_{261}$ the
local graph of a point is the rook's graph $L_2(8)$ (Proposition~\ref{prop:points261}); it is the only local graph with
three eigenvalues; all others have between $5$ and $40$ distinct eigenvalues and are not strongly regular. The numbers
of distinct eigenvalues are in Table~\ref{tab:props}. The smallest ones are $5$ (the points of $\Gamma^P_{261}$: $14$,
$6$, $0$, $-2$, $-8$; the pairs of $\Gamma_{232}$), $6$ (the cells of $\Gamma^{(2)}_{160}$: $18$, $6$, $3$, $0$, $-3$, $-6$;
the vertices of $\Eset\times\F_8^*$ in $\Gamma_{232}$) and $8$ (the vertices of $\Eset$ in $\Gamma^Q_{280}$). In $\Gamma_{232}$ the
local graph of a pair has the spectrum $14^1\,5^{14}\,(2.873)^6\,(-2)^{36}\,(-4.873)^6$, and that of a vertex of
$\Eset\times\F_8^*$ the spectrum $14^1\,5^{16}\,0^9\,(-1)^{12}\,(-3)^{18}\,(-4)^7$.

\subsection{Non-isomorphism}
Within each row the graphs are pairwise non-isomorphic: their nauty canonical forms differ (Section~\ref{sec:verify}),
and so do the invariants of Table~\ref{tab:props}. For $(160,54,18,18)$ the $2$-ranks $54$, $34$, $44$ already
distinguish the three graphs; for $261$ and $280$ the orders of the automorphism groups do, and so do the numbers
$0$ and $252$ (for $261$) and $37$ and $289$ (for $280$) of Hoffman cocliques; for $280$ also the $2$-ranks
$\mathrm{rk}_2(A+I)=136$ and $64$. The graphs were found by
different search runs and are not related by switching as far as we know; we have not tested Godsil--McKay or other
switchings between them.

\begin{remark}
For $\lambda=\mu$, i.e.\ for $\srg(160,54,18,18)$ and $\srg(280,63,14,14)$, the adjacency matrix is the incidence
matrix of a symmetric $2$-$(160,54,18)$ resp.\ $2$-$(280,63,14)$ design with a polarity without absolute points. We have not
studied these designs.
\end{remark}

\section{How the graphs were found}\label{sec:search}

\subsection{Tables of marks}
The \emph{table of marks} of a finite group $G$, introduced by Burnside \cite{Burnside}, is the square matrix, indexed by
the conjugacy classes of subgroups, whose entry $(H,K)$ is the number of fixed points of $K$ on the coset space $G/H$.
It determines, without constructing any permutation action, the lengths of the suborbits of $G$ on $G/H\times G/K$:
the stabiliser $H$ of a point of $G/H$ acts on $G/K$, and its orbit lengths can be read off from products of rows of
the table (Ivanov, Klin, Tsaranov and Shpektorov \cite{IKTS}). GAP's TomLib \cite{TomLib} contains the tables of marks of
$414$ groups, among them $C_2\times\PGaL(2,8)$ (\code{L2(8):3x2}) and $2^4{:}(S_3\times S_3)$ (\code{2\^{}4:(S3xS3)}), with
the function \code{DecomposedFixedPointVector} that performs this computation.

\subsection{The search}
In \cite{KovalMO} we searched for strongly regular graphs that are unions of symmetrised orbitals of a group $G$ acting
on $G/H_1\sqcup G/H_2$. The search behind the present paper ran on three servers ($3\times48$ cores) from 11 October
2026, in a public Docker image built for this purpose, and covered four kinds of actions, for all $414$ TomLib groups
and all $1393$ parameter sets marked ``?'' in \cite{BrouwerTable} on 10 October 2026 (for the two-orbit kinds, the
$1323$ with integral eigenvalues):
\begin{itemize}
\item \emph{P2}: two orbits $G/H_i\sqcup G/H_j$, at higher ranks than in \cite{KovalMO};
\item \emph{T3}: three orbits $G/H_i\sqcup G/H_j\sqcup G/H_k$, $i\le j\le k$, subgroups at any depth;
\item \emph{C2}, \emph{C3}: $G\times C_m$, $m\in\{2,3\}$, on two orbits, each of which is $G/H$ with $C_m$ acting
trivially, $m$ copies of $G/H$ permuted cyclically by $C_m$, or $G/H_0$ with $C_m$ acting through
$N_G(H_0)/H_0$.
\end{itemize}
Each (action, parameter set) pair was decided exactly in three steps. First, the partition into $G$-orbits of a
$G$-invariant graph is equitable, and its quotient matrix must have integer entries, row sums $k$, entries that are sums
of suborbit lengths, and eigenvalues other than $k$ in $\{r,s\}$; for three orbits the trace and the sum of the $2\times2$
principal minors are checked. Second, an exact subset-sum test asks whether the suborbit lengths can produce the
required degrees. Third, for the survivors the permutation action and all structure constants $p^c_{ab}$ of the
coherent configuration are built, and the quadratic system
\[ \sum_{a,b}x_ax_b\,p^c_{ab}=\lambda x_c+\mu(1-x_c)\quad\text{for every non-diagonal class }c, \]
with a $0/1$ variable $x_a$ per symmetrised orbital and the degree equations, is solved by the CP-SAT solver of OR-Tools
\cite{ORTools} with a limit of $30$\,s; every solution is expanded to the full matrix and checked by exact integer
arithmetic. Each start of the image first runs must-find controls: the graph $\srg(576,253,112,110)$ of
\cite{KovalMO} from two different actions, $\srg(1024,495,238,240)$, the Higman--Sims graph from a two-orbit action of
$S_7$ and from the three-orbit action of $M_{22}$ on $1+22+77$ points, the complement of the Schl\"afli graph, and a
planted non-strongly-regular graph that must be rejected. The sweep starts only if all controls pass.

The search is not complete: actions are limited by a rank bound, groups without a TomLib table are not covered, and
neither are four or more orbits apart from the $G\times C_m$ cases. Nothing in this paper depends on its completeness.

\subsection{The hits, and all fusions of the same actions}\label{sec:hits}
The servers reported five graphs on the four open rows:
$\srg(232,63,14,18)$, $\srg(261,64,14,16)$ and $\srg(280,63,14,14)$ from the T3 actions of $C_2\times\PGaL(2,8)$ of
Table~\ref{tab:tomlib}; $\srg(160,54,18,18)$ from the C3 action of $2^4{:}(S_3\times S_3)\times C_3$ on three copies of
$W/D_{12}$ and $W/(S_3\times S_3)$ ($3\cdot48+16$); and a second $\srg(160,54,18,18)$ from the T3 action of
$2^4{:}(S_3\times S_3)$ on $96+48+16$ points (Section~\ref{sec:160bc}).

The decider stops at the first solution of each (action, parameter set) pair. We therefore rebuilt every hit action
from scratch in GAP (orbitals as orbits on ordered pairs, without the search code) and enumerated \emph{all} unions of
symmetrised orbitals with the given parameters, with CP-SAT in all-solutions mode; each solution was checked exactly
and classified by canonical form (Table~\ref{tab:fusions}). This gave three graphs that the servers had not reported:
$\Gamma^{(3)}_{160}$, $\Gamma^Q_{261}$ and $\Gamma^Q_{280}$. The product rule and the quotient rule of
Construction~\ref{con:pg18} were then found by computing, for each fusion, the adjacency as a function of the
intersection size, the cross ratio and the labels (\code{rules\_q8.g}).

\begin{table}[ht]
\caption{All fusions of the hit actions. ``Sym.'' is the number of symmetrised non-diagonal orbitals; all enumerations
finished (status \code{OPTIMAL}, i.e.\ complete).}\label{tab:fusions}
\centering\small
\begin{tabular}{@{}lllrrl@{}}
\toprule
group & action & $v$ & sym. & fusions & classes\\
\midrule
$C_2\times\PGaL(2,8)$ & T3, classes $31,53,54$ & $168+36+28$ & $28$ & $3$ & $\Gamma_{232}$\\
$C_2\times\PGaL(2,8)$ & T3, classes $27,53,57$ & $216+36+9$ & $31$ & $6$ & $\Gamma^P_{261}$ ($3$), $\Gamma^Q_{261}$ ($3$)\\
$C_2\times\PGaL(2,8)$ & T3, classes $27,53,54$ & $216+36+28$ & $33$ & $6$ & $\Gamma^P_{280}$ ($3$), $\Gamma^Q_{280}$ ($3$)\\
$2^4{:}(S_3\times S_3)\times C_3$ & C3, classes $60$ (copies), $105$ & $3\cdot48+16$ & $22$ & $2$ & $\Gamma^{(1)}_{160}$\\
$2^4{:}(S_3\times S_3)\times C_3$ & C3, classes $66$ (copies), $105$ & $3\cdot48+16$ & $22$ & $2$ & $\Gamma^{(1)}_{160}$\\
$2^4{:}(S_3\times S_3)$ & T3, classes $25,60,105$ & $96+48+16$ & $43$ & $4$ & $\Gamma^{(2)}_{160}$ ($2$), $\Gamma^{(3)}_{160}$ ($2$)\\
$\Gamma_8$ & $\Ptwo\times\F_8^*\cup\Pone$ & $252+9$ & $10$ & $3$ & $\Gamma^Q_{261}$\\
$\Gamma_8$ & $\Ptwo\times\F_8^*\cup\Eset$ & $252+28$ & $10$ & $3$ & $\Gamma^Q_{280}$\\
$\Gamma_8$ & $\Eset\times\F_8^*\cup\Ptwo$ & $196+36$ & $9$ & $3$ & $\Gamma_{232}$\\
\bottomrule
\end{tabular}
\end{table}

\emph{The multiplicity $3$ of the $q=8$ classes.} For $m\in\{1,2,3\}$ let $\Gamma^\star_v(m)$ be the graph of
Construction~\ref{con:pg18} with $\chi^{\pm1}$ replaced by $\chi^{\pm m}$ (so $\Gamma^\star_v(1)=\Gamma^\star_v$), on the same
vertex set; every exponent $\pm m$ with $7\nmid m$ is one of these three up to sign. (i) $\Gamma^\star_v(m)$ is
isomorphic to $\Gamma^\star_v$ via $(X,c)\mapsto(X,c^m)$ (Section~\ref{sec:pg18}). (ii) The proof of
Proposition~\ref{prop:inv}(2) holds verbatim for every exponent: $\SL(2,8)$ and $t$ preserve $\chi^m$ and $d$, $\phi$
squares both, and $\iota$ inverts $d$; so $\Gamma^Q_v(m)$ is invariant under $\Gamma_8$, and $\Gamma^Q_v(m)$ and
$\Gamma^P_v(m)$ are invariant under its subgroup $C_2\times\PGaL(2,8)$, i.e.\ each is a union of orbitals of the
corresponding action. (iii) The three graphs $\Gamma^\star_v(1)$, $\Gamma^\star_v(2)$, $\Gamma^\star_v(3)$ are pairwise
distinct as labelled graphs on the common vertex set, for each of the five pairs $(v,\star)$ (computer check by the
referee with its own builder, \code{r2\_build\_q8.log}, and canonical forms in \code{r2c\_canon.log}). The
$\Gamma_8$-actions of Table~\ref{tab:fusions} have exactly $3$ fusions, and the $C_2\times\PGaL(2,8)$-actions on
$216+36+9$ and $216+36+28$ points exactly $3+3$ (Section~\ref{sec:groups} identifies these TomLib actions with the
explicit model). By (i)--(iii) the graphs $\Gamma^\star_v(m)$, $m=1,2,3$, are three distinct fusions of each class, so
they are all of them: the fusions of each $q=8$ class are exactly the graphs with exponents $\pm1$, $\pm2$, $\pm3$.
For the $232$-type action of $C_2\times\PGaL(2,8)$ the product rule gives no strongly regular graph, which is why that
line of the table has $3$ fusions only. The audit's own enumeration of the same actions gave the same numbers of
fusions and classes.

\emph{Scope of these enumerations, and why three graphs were missed.} Each line of Table~\ref{tab:fusions} is a
statement about one action only: these are all unions of orbitals of that group on that vertex set with the given
parameters. The servers missed $\Gamma^{(3)}_{160}$, $\Gamma^Q_{261}$ and $\Gamma^Q_{280}$ only because the decider
stops at the first solution of each (action, parameter set) pair; the hit action of each of them also has a solution
in another class, which was the one reported.

\section{The family question}\label{sec:family}

The vertex numbers of Construction~\ref{con:pg18} are polynomials in $q=8$: $\frac12(q+1)(q^2-q+2)=261$,
$\frac12q(q-1)(q+2)=280$ and $\frac12q(q^2-q+2)=232$, and the parameters are those of $\mathrm{pg}(q,q-1,2)$,
$\mathrm{pg}(q+1,q-2,2)$ and $\mathrm{pg}(q-1,q,2)$. Over $\PG(1,q)$, $q=2^e$, the construction makes sense with
labels in $\F_q^*$ and the group $\Gamma_q=(\SL(2,q)\times C_{q-1})\rtimes(\langle\phi\rangle\times\langle\iota\rangle)$.
We tested whether it continues.

\begin{computation}\label{comp:family}
In the explicit model over $\PG(1,q)$, with the group $\Gamma_q$, with its subgroup without the label shift $t$
(isomorphic to $C_2\times\PGaL(2,q)$), and for $q=16$ also with $\Gamma_{16}$ without $\phi$, all unions of
symmetrised orbitals on the three vertex sets $(\Ptwo\times\F_q^*)\cup\Pone$, $(\Ptwo\times\F_q^*)\cup\Eset$ and
$(\Eset\times\F_q^*)\cup\Ptwo$ were searched with CP-SAT:
\begin{enumerate}
\item $q=4$ ($v=35$, $36$, $28$): with no parameters prescribed (only $k\le(v-1)/2$ and $1\le\mu<k$), over $75$
combinations of orbit types, the only strongly regular graphs on these vertex sets are on $(\Ptwo\times\F_4^*)\cup\Pone$:
two classes of $\srg(35,16,6,8)$. The quotient rule gives the complement of the Grassmann graph $J_2(4,2)$, i.e.\ the
skew-lines graph of $\PG(3,2)$, with $|\Aut|=8!$ (same canonical form); the product rule gives a graph with
$|\Aut|=1440$. The parameter set is classical: all $\srg(35,16,6,8)$ are known, they are the complements of the
$3854$ descendants of the $227$ regular two-graphs on $36$ vertices \cite{McKaySpence}. There is no strongly regular graph
of the $280$- or $232$-type.
\item $q=16$ ($v=2057$, $2160$, $1936$) with the target parameters $(2057,256,30,32)$, $(2160,255,30,30)$,
$(1936,255,30,34)$: \code{INFEASIBLE} (complete) under $\Gamma_{16}$, under $C_2\times\PGaL(2,16)$ (five orbits, $175$,
$185$, $164$ symmetrised orbitals) and under $\Gamma_{16}$ without $\phi$. The TomLib-type actions of
$C_2\times\PGaL(2,16)$, with $1+2e=9$ copies of $\Ptwo$ or $\Eset$ (one for the label $1$ and $2e=8$ for the other
labels) in place of the $q-1=15$ copies of the explicit model (so $v=9\cdot136+17=1241$, $9\cdot136+120=1344$,
$9\cdot120+136=1216$), are
\code{INFEASIBLE} (complete) with no parameters prescribed.
\item $q=32$ ($v=16401$, $16864$, $15904$) with the target parameters: \code{INFEASIBLE} (complete) under $\Gamma_{32}$
only. The subgroup of $\Gamma_{32}$ without $t$ was not searched at $q=32$, so for that group the question is open.
\item The monomial rules $d\in\{\chi^{m},\chi^{-m}\}$, for every exponent $m$ and both rules, are not strongly regular for
$q=16$ ($48$ runs, exact rows of $A^2$).
\end{enumerate}
The same code re-finds all five classes of Construction~\ref{con:pg18} for $q=8$ and the skew-lines graph for $q=4$.
Here \code{INFEASIBLE} (complete) is the solver status of an exhaustive search: no union of orbitals of the stated group
has the stated parameters. Each verdict quoted is this status, not \code{UNKNOWN} or a timeout.
\end{computation}

The independent audit re-ran (1), the $\Gamma_{16}$ and $C_2\times\PGaL(2,16)$ cases of (2) and the $\Gamma_{32}$ case of
(3) with its own generators and its own fusion enumerator, controlled by re-finding the five $q=8$ classes and the
skew-lines graph at $q=4$; all its verdicts were \code{INFEASIBLE} (complete), and at $q=4$ it found the same two
classes. It did not re-run $\Gamma_{16}$ without $\phi$, the TomLib-type actions at $q=16$ or the monomial rules of (4);
the latter are subsumed by its $\Gamma_{16}$ verdict.

Two observations explain part of this. First, the rules for the $280$- and $232$-types need a primitive cube root of
unity among the values $\chi(\pi,Y)$, $Y\in\Eset$, whose order divides $q+1$ (Lemma~\ref{lem:cr}(3) for general $q$);
so $3\mid q+1$, i.e.\ $e$ odd, and for $q=4,16$ the cross-type edges of the rules are empty. Second, the TomLib action of
$C_2\times\PGaL(2,q)$ on $1+2e$ copies matches $\Ptwo\times\F_q^*$ only if $2e+1=q-1$, i.e.\ $q=8$. For $q=8$ the group
$(C_2\times\PGaL(2,8))/\PSL(2,8)\cong C_6$ coincides with $\Aut(\F_8^*)$, and the label shift $t$ of $\Gamma_8$ has no counterpart in
TomLib. We conclude that within these models the graphs for $q=8$ are sporadic; the $261$-type rule has a classical
member at $q=4$ and the new one at $q=8$ only. Computation~\ref{comp:family} says nothing about other constructions
with these parameters for $q\ge16$.

For $(160,54,18,18)$ we know of no natural family: candidate groups such as $2^6{:}S_3^3$ or groups of shape $3^4{:}\dots$
have no table of marks in TomLib, and we did not find a canonical generalisation of the grid-and-flags model. We did not
pursue this further.

\section{Verification}\label{sec:verify}

\subsection{The standalone verifier}
Appendix~\ref{app:verify} lists \code{verify\_srg.py}, the verifier of \cite{KovalMO}, a program of about $60$ lines
that uses only the Python standard library. It decodes graph6 itself, rejects malformed input, checks that the graph
is loopless and $k$-regular, and computes the number of common neighbours of every pair of vertices with integer
bitsets; the graph is accepted iff these numbers take one value $\lambda$ on edges and one value $\mu$ on non-edges.
The complete run log on the eight files:
{\scriptsize
\begin{verbatim}
# 2026-10-12  Python 3.12.3  verify_srg.py sha256 26954cc37ba0bc89
G160.g6:1  n=160  OK srg(160,54,18,18); complement srg(160,105,68,70)
G160b.g6:1  n=160  OK srg(160,54,18,18); complement srg(160,105,68,70)
G160c.g6:1  n=160  OK srg(160,54,18,18); complement srg(160,105,68,70)
G232.g6:1  n=232  OK srg(232,63,14,18); complement srg(232,168,122,120)
G261a.g6:1  n=261  OK srg(261,64,14,16); complement srg(261,196,147,147)
G261b.g6:1  n=261  OK srg(261,64,14,16); complement srg(261,196,147,147)
G280a.g6:1  n=280  OK srg(280,63,14,14); complement srg(280,216,166,168)
G280b.g6:1  n=280  OK srg(280,63,14,14); complement srg(280,216,166,168)
\end{verbatim}}

\subsection{Independent programs}
Strong regularity of each graph was checked by the following programs. They were written at different times, decode
graph6 independently and use different arithmetic; the rebuild (3) reuses the orbital-labelling routine of the search
code, but not its decider, and the programs \code{paper\_rules.py} and \code{verify\_srg.py} share no code with any of
the others.
\begin{enumerate}
\item the search decider, which expands each CP-SAT solution to the full matrix and checks $A^2$ in $64$-bit integers,
and the recorder inside the image, which re-checks the graph6 output with its own decoder;
\item at home, \code{verify\_g6.py} (own graph6 decoder, set intersections) and \code{dn\_check.py} (own decoder, row-by-row
integer $A^2$, connectivity, \code{dreadnaut} for $|\Aut|$ and canonical form);
\item the rebuild from TomLib (\code{orbitals.g}, \code{fuse.py}, \code{fuse\_job.py}): orbitals computed in GAP, all fusions
enumerated, each solution checked by exact $A^2$;
\item \code{rule\_family.py}, which builds the graphs of Construction~\ref{con:pg18} from the rules (NumPy), and
\code{paper\_rules.py} (Appendix~\ref{app:build}), written for this paper from the wording of Section~\ref{sec:con} alone,
in pure Python with its own field arithmetic, which builds $\Gamma^P_{261}$, $\Gamma^Q_{261}$, $\Gamma^P_{280}$,
$\Gamma^Q_{280}$, $\Gamma_{232}$ and $\Gamma^{(1)}_{160}$ and checks them;
\item \code{structure.py}, which computes the exact integer spectrum, and \code{verify\_srg.py} above.
\end{enumerate}
$\Gamma^{(2)}_{160}$ and $\Gamma^{(3)}_{160}$ have no prose construction and are covered by (1)--(3) and (5), and by
the TomLib snippet of Section~\ref{sec:160bc} (\code{paper\_160bc.g}).

\emph{Independent audit.} Finally, a blind audit by a session of a different model family (see the
Acknowledgements) rebuilt everything from the prose of the analysis note, without importing or calling any of the
programs above: its own arithmetic in $\F_{2^m}$ and cross ratios, its own graph6 codec, its own GAP orbital extractor
and CP-SAT fusion enumerator, and its own C clique and coclique enumerator (\code{scripts/\brk audit\_twoorbit8\_fable/}).
All eight graphs rebuilt this way (the five $q=8$ graphs from the cross-ratio rules, $\Gamma^{(1)}_{160}$ from the
grid-and-flags rule, $\Gamma^{(2)}_{160}$ and $\Gamma^{(3)}_{160}$ from TomLib) have the canonical forms of the published
files (nauty \code{labelg}, hashed with SHA-256), and pass the exact check of $A^2$. The audit also confirmed the orders
and structures of the automorphism groups, the vertex orbits, the $p$-ranks, the clique, coclique and local-graph data
of Section~\ref{sec:structure}, and the family verdicts of Computation~\ref{comp:family} as stated there. Its report and
outputs are \code{docs/\brk audit\_twoorbit8\_fable\_2026\_10\_12.md} and \code{out/\brk audit\_twoorbit8\_fable/}.

\emph{Referee.} The second version was then refereed by a further session of the same model family as the audit, with its
own code and without reading the code of the analysis or of the audit (\code{scripts/\brk referee\_twoorbit\_fable/},
\code{out/\brk referee\_twoorbit\_fable/}). It re-implemented the constructions from the wording of Section~\ref{sec:con},
with a different model of $\F_{64}$ ($\F_2[x]/(x^6+x^5+1)$), a different vertex order and a different encoding of the
grid, and obtained the canonical forms of the six published files with a prose construction (both orientations of
rule (3) of Construction~\ref{con:160}); it reproduced the SHA-256 sums, parameters, spectra, $|\Aut|$ and vertex orbits
of all eight files, the Delsarte clique counts and the exact-cover result (own Algorithm~X, with controls), the Hoffman
coclique counts (own enumerator, complete), the $p$-ranks, the local spectra, the orbital counts of
Table~\ref{tab:fusions}, the TomLib data, the group orders $21168$ and $3024$ on its own generators and the $q=4$ family
result. It supplied the computation behind the multiplicity statement of Section~\ref{sec:hits}.

\subsection{Canonical forms and checksums}
\code{dn\_check.py} runs \code{dreadnaut} \cite{nauty} on each file and hashes the canonically relabelled adjacency
lists (SHA-256 of the canonical graph, not nauty's short invariant hash). A second canonical labelling with nauty's
\code{labelg} (\code{canon.sh}) gives the same partition into isomorphism classes. The graphs built by
\code{paper\_rules.py} from Section~\ref{sec:con} have the same canonical hashes as the files:
\begin{center}\small
\begin{tabular}{@{}llrll@{}}
\toprule
file & graph & $|\Aut|$ & canonical hash (16 hex) & also built by\\
\midrule
\code{G160.g6} & $\Gamma^{(1)}_{160}$ & $1728$ & \code{44ad249c73f95631} & Constr.~\ref{con:160}\\
\code{G160b.g6} & $\Gamma^{(2)}_{160}$ & $1728$ & \code{91d66c190396528a} & fusion only\\
\code{G160c.g6} & $\Gamma^{(3)}_{160}$ & $576$ & \code{b1b59aabf7ed5c02} & fusion only\\
\code{G232.g6} & $\Gamma_{232}$ & $21168$ & \code{fffe11ff01375faa} & Constr.~\ref{con:pg18}(3)\\
\code{G261a.g6} & $\Gamma^P_{261}$ & $3024$ & \code{da5644a8f394d82f} & Constr.~\ref{con:pg18}(1), $P$\\
\code{G261b.g6} & $\Gamma^Q_{261}$ & $21168$ & \code{a9bb68285b05e576} & Constr.~\ref{con:pg18}(1), $Q$\\
\code{G280a.g6} & $\Gamma^P_{280}$ & $3024$ & \code{40842d043ca5021f} & Constr.~\ref{con:pg18}(2), $P$\\
\code{G280b.g6} & $\Gamma^Q_{280}$ & $21168$ & \code{b6a29c47126db021} & Constr.~\ref{con:pg18}(2), $Q$\\
\bottomrule
\end{tabular}
\end{center}

\section{Novelty}\label{sec:novelty}

We claim that the four parameter sets had no known construction, as far as we can determine, and list what we
checked.

\emph{Brouwer's table.} On 11 and 12 October 2026 we read the live pages of \cite{BrouwerTable}. The rows were
\code{? 160 54 18 18} (comment ``pg(9,5,3) does not exist (no 2-graph* for line graph)''), \code{? 232 63 14 18}
(``pg(7,8,2)?''), \code{? 261 64 14 16} (``pg(8,7,2)?'') and \code{? 280 63 14 14} (``pg(9,6,2)?''); the complements
are on the same rows and carry no further comment. The references page of the table (\code{srgtabrefs.html}) mentions
none of the four parameter sets. The audit re-read these pages independently on 12 October 2026 with the same result.
None of the four parameter sets belongs to a regular two-graph or to a descendant of one ($v-1-2k\notin\{-1-2r,-1-2s\}$
and $k\neq2\mu$), so no construction can be hidden behind a two-graph entry of the table.

\emph{Literature.} The groups $\PSL(2,8)$, $\PGaL(2,8)$ and their actions have been used for many constructions of
strongly regular and related graphs by the Rijeka group; the closest item we found is a directed strongly regular
graph with parameters $(63,11,8,1,2)$ and automorphism group $L_2(8){:}3$ \cite{BCS24}. Their methods construct
vertex-transitive graphs or graphs from designs, and none of our graphs is vertex-transitive. Web searches
(12 October 2026) for each parameter set with and without the prefix ``srg'', for the complements, for
``$\mathrm{pg}(7,8,2)$'', ``$\mathrm{pg}(8,7,2)$'', ``$\mathrm{pg}(9,6,2)$'', for constructions from $\PGaL(2,8)$ and
$\PSL(2,8)$, and for recent preprints announcing new strongly regular graphs found no construction of a graph with any of
these parameter sets; the audit repeated these searches independently and also searched arXiv for 2025 and 2026.
The closest recent items concern other parameters: directed strongly regular graphs from linear groups
(Crnkovi\'c, \v{S}vob and coauthors), pseudo-geometric graphs with a regular point (van Dam and Guo, parameter sets on
$85$ and $156$ vertices), and several 2026 arXiv preprints on other parameter sets. MathSciNet and zbMATH were not
searched, the full text of \cite{BvM} was not searched, and a construction inside a paper on another subject could have
been missed.

\emph{Claim.} The eight graphs are new as far as we can determine: the four parameter sets had no known construction
in Brouwer's live table (including \code{srgtabrefs.html}) on 12 October 2026, and none was found by the web and arXiv
(2025--2026) searches described above; MathSciNet, zbMATH and the full text of \cite{BvM} were not searched.

\emph{Why $q=8$.} The rules of the $280$- and $232$-types need a primitive cube root of unity among the cross ratios of
a pair of $\PG(1,q)$ and an element of $\Eset$, whose order divides $q+1$; so $3\mid q+1$, i.e.\ $q=2^e$ with $e$ odd
(Section~\ref{sec:family}). Hence $q=4$ and $q=16$ are excluded by the rule itself, and $q=32$ is the only larger
value that was tested.

\section{Status of the claims}\label{sec:status}

\begin{table}[ht]
\caption{How each claim is established.}\label{tab:status}
\centering\small
\begin{tabular}{@{}p{0.52\textwidth}p{0.42\textwidth}@{}}
\toprule
Claim & Established by\\
\midrule
Lemmas~\ref{lem:cr}, \ref{lem:counts}; Proposition~\ref{prop:inv} (valencies, $\Gamma_8$ and $C_2\times\PGaL(2,8)$ act,
$|\Gamma_8|=21168$, $|C_2\times\PGaL(2,8)|=3024$, $\phi$ of order $3$, orbits); Proposition~\ref{prop:points261} (point
rows of $\Gamma^\star_{261}$, local graph $L_2(8)$) & hand\\
$W\times C_3$ preserves $\Gamma^{(1)}_{160}$; valency of a cell; cells and $\Eset$ are Hoffman cocliques; the listed
Delsarte cliques are cliques & hand\\
$W\cong$ TomLib $2^4{:}(S_3\times S_3)$, primitive on cells & computer (GAP)\\
the eight graphs are strongly regular (Computations~\ref{comp:pg18}, \ref{comp:160}) & computer: exact check by
the programs of Section~\ref{sec:verify} (for $\Gamma^{(2)}_{160},\Gamma^{(3)}_{160}$ without the rule builders)\\
$|\Aut|$, structure of $\Aut$, orbits, ranks & computer (nauty; GAP); $\Aut=\Gamma_8$ for the quotient graphs from
$\Gamma_8\le\Aut$ and $|\Aut|=|\Gamma_8|$; audit: $\Gamma_8\cong\Aut\Gamma^Q_{261}$ in GAP\\
pairwise non-isomorphism within each row & computer (canonical forms, two tools; invariants)\\
the rule of Construction~\ref{con:160} reproduces the search hit & computer (exhaustive comparison; canonical form)\\
numbers of Delsarte cliques; not geometric & computer (complete enumeration); $160$, $280$: no $10$-clique; $261$:
$46$, $100<232$ lines; $232$: exact cover \code{INFEASIBLE} (complete, three programs)\\
Hoffman cocliques: counts for $\Gamma^{(i)}_{160}$, $\Gamma^Q_{261}$; none in $\Gamma_{232}$ & computer (CP-SAT, complete;
reproduced by the audit's and the referee's enumerators)\\
Hoffman cocliques: none in $\Gamma^P_{261}$; exactly $37$ in $\Gamma^P_{280}$ and $289$ in $\Gamma^Q_{280}$ & computer (audit
enumerator, complete; CP-SAT incomplete; reproduced by the referee's enumerator); orbit decomposition: GAP\\
structure of the $252$ Hoffman cocliques of $\Gamma^Q_{261}$ (one point, one copy of each pair avoiding it) & hand\\
fusions of each $q=8$ class are the exponents $\pm1,\pm2,\pm3$ (Section~\ref{sec:hits}) & hand, from the fusion counts and
the referee's check that the three exponent graphs are distinct\\
$p$-ranks, local graphs & computer (exact)\\
all fusions of the hit actions (Table~\ref{tab:fusions}) & computer (CP-SAT, complete enumeration)\\
family results (Computation~\ref{comp:family}) & computer (CP-SAT, \code{INFEASIBLE} (complete) for the stated groups
only; $q=32$ without $t$ not searched)\\
$\Gamma^{(2)}_{160}$, $\Gamma^{(3)}_{160}$ are the graphs of the orbital lists of Section~\ref{sec:160bc} & computer
(GAP snippet; canonical forms; exact check)\\
all computer results above & reproduced by the independent audit, except where stated in Section~\ref{sec:verify} and
Computation~\ref{comp:family}; most of them reproduced again by the referee (Section~\ref{sec:verify})\\
status in \cite{BrouwerTable} on 11 and 12 October 2026 & reading the live pages (twice, independently)\\
\bottomrule
\end{tabular}
\end{table}

\section*{Data availability}
{\raggedright The eight graph6 files, the list of their SHA-256 checksums (\code{SHA256SUMS\_8graphs.txt}), the
standalone verifiers, the builder of Appendix~\ref{app:build}, the TomLib snippet \code{paper\_160bc.g} of
Section~\ref{sec:160bc}, the rule scripts (\code{rule\_family.py}, \code{rules\_q8.g}, \code{rules160.g},
\code{gamma\_family.g}), the coclique orbit script \code{cocl280\_orbits.g}, and the scripts and logs of the
independent audit and of the referee are deposited at Zenodo in the archive \code{new\_srgs\_twoorbit\_data.zip},
doi:\texttt{10.5281/zenodo.XXXXXXX} [placeholder: the DOI is assigned on deposit and will be inserted in the next
version]. Each graph file contains one graph6 line, ending in LF. The files
\code{G160.g6}, \code{G232.g6}, \code{G261a.g6}, \code{G280a.g6} are the search hits in the vertex order of the search,
\code{G160b.g6} is the canonical form of the second hit on $160$ vertices, and \code{G160c.g6}, \code{G261b.g6},
\code{G280b.g6} are fusions in the vertex order of the rebuild; \code{paper\_rules.py} writes the graphs of
Section~\ref{sec:con} in the vertex order of its listing. SHA-256 checksums:\par}
\begin{center}\scriptsize
\begin{tabular}{@{}ll@{}}
\code{G160.g6} & \code{ac81a833841a785343eb48eed7d42a3ec6dde096a6ddcf9fc386339713ab3f35}\\
\code{G160b.g6} & \code{aea444beb1e20fb50dfff81c82151630ec5b148d4a62838eebca54119f2cd0cd}\\
\code{G160c.g6} & \code{b8b704026038b6ea811b4fe942ba47e9cb45f6d7c1e3962a4d2d90a5eee6f82e}\\
\code{G232.g6} & \code{1329c8c0786a3866f8a46611f33c1b3808c0616ac78db2376594e7b59eabe57a}\\
\code{G261a.g6} & \code{a617f1302d361592aae059c062f089a619999b432228ae80603191bbd694f986}\\
\code{G261b.g6} & \code{d7b9b95afd8db2194d7b2eadf7602c0ec497fd5cefef25c6cc194af28ee31c3e}\\
\code{G280a.g6} & \code{fe5ea67d817b5855f044e48eb3e28ca68e3ea0d7a114a6ff9a95ab793ad6b565}\\
\code{G280b.g6} & \code{8a9cbb0b9cb9dfaaa72e8d17f00e016bbaa983d78c869647db21673dcf6a0353}\\
\end{tabular}
\end{center}
{\raggedright The analysis programs (GAP and Python) and their logs are in \code{scripts/\brk
new\_srgs\_twoorbit\_2026\_10\_11/} and \code{out/\brk new\_srgs\_twoorbit\_2026\_10\_11/} of the author's repository and are
available from the author; the search image is described in \code{docs/\brk remote\_search\_image\_2026\_10\_11.md}. The
audit's programs and outputs are in \code{scripts/\brk audit\_twoorbit8\_fable/} and \code{out/\brk audit\_twoorbit8\_fable/},
its report in \code{docs/\brk audit\_twoorbit8\_fable\_2026\_10\_12.md}; the referee's programs and logs are in
\code{scripts/\brk referee\_twoorbit\_fable/} and \code{out/\brk referee\_twoorbit\_fable/}, its report in
\code{docs/\brk referee\_new\_srgs\_twoorbit\_v2\_fable\_2026\_10\_12.md}.\par}

\section*{Acknowledgements}
\emph{Use of AI systems.} This work was done with substantial assistance from AI systems. They are not authors; the
author is responsible for all content and is the mathematical expert who must accept every claim. Claude (Anthropic)
built the search image with its controls (one session); a coordinating session re-verified the server hits with
independent checkers; an analysis session rebuilt the actions from scratch, enumerated all fusions, found the explicit
rules, the group $\Gamma_8$ and the grid-and-flags model, computed the invariants and ran the family searches; a further
session wrote this paper and, as a check of the text, re-implemented the constructions from the wording of
Section~\ref{sec:con} (Appendix~\ref{app:build}). These sessions used the same model family, so their agreement is
evidence of correct computation but not an independent mathematical review. The first version was then audited blind
by a session of a different model family (Claude Fable), which re-implemented every construction and computation from
the prose of the analysis note with its own code (Section~\ref{sec:verify}), confirmed all eight graphs and all
structural and family claims, decided the Hoffman cocliques of $\Gamma^P_{261}$ and of the two $280$ graphs, and listed
the corrections made in the second version: the labelling of the $2$-ranks, the symmetric statement of rule (3) of
Construction~\ref{con:160}, the local graph data, the per-row non-geometry arguments, the status words and scope of the
family and fusion results, a proof of $|\Gamma_8|$, and the novelty wording. The second version was then reviewed by a
referee session of the same model family as the audit (Claude Fable), with its own code written from the text of the
paper (Section~\ref{sec:verify}); it re-derived the hand proofs, reproduced the computations, confirmed the exact
coclique counts of the $280$ graphs with a third program, supplied the check behind the multiplicity statement of
Section~\ref{sec:hits}, and asked for the corrections made in this version: a gap in the wording of the proof of
Lemma~\ref{lem:counts}(2), the notation $W$, the printed orbital lists of $\Gamma^{(2)}_{160}$ and $\Gamma^{(3)}_{160}$, the two
classes of $D_{12}$, the citation for $\srg(35,16,6,8)$, the exact coclique counts, the bibliography and the wording of
the abstract. Every statement is established as recorded in Table~\ref{tab:status}.

\appendix
\section{The standalone verifier}\label{app:verify}
\begin{lstlisting}
#!/usr/bin/env python3
"""Standalone exact verifier (Python 3 standard library only).
For every graph6 line in the given files: decode it, check that the graph is simple and k-regular, and check
A^2 = k I + lambda A + mu (J - I - A) entry by entry in exact integers (common-neighbour counts of all pairs,
computed with Python integers as bitsets).  Prints the parameters and OK, or the first failure.
Usage: verify_srg.py FILE.g6 [...] """
import sys

def decode(line):
    b = [ord(c) - 63 for c in line.strip()]
    if any(x < 0 or x > 63 for x in b): raise ValueError('not graph6')
    if b[0] < 63: n, pos = b[0], 1
    elif b[1] < 63: n, pos = (b[1] << 12) | (b[2] << 6) | b[3], 4
    else: raise ValueError('n too large')
    need = n * (n - 1) // 2
    if len(b) - pos != (need + 5) // 6: raise ValueError('wrong length')
    rows = [0] * n
    q = 0
    for j in range(1, n):
        for i in range(j):
            if (b[pos + q // 6] >> (5 - q % 6)) & 1:
                rows[i] |= 1 << j; rows[j] |= 1 << i
            q += 1
    return n, rows

def check(n, rows):
    if any(rows[x] >> x & 1 for x in range(n)): return 'FAIL loop'
    deg = {bin(r).count('1') for r in rows}
    if len(deg) != 1: return 'FAIL not regular: degrees %s' % sorted(deg)
    k = deg.pop()
    if not 0 < k < n - 1: return 'FAIL complete or empty'
    lam = mu = None
    for x in range(n):
        rx = rows[x]
        for y in range(x + 1, n):
            c = bin(rx & rows[y]).count('1')
            if rx >> y & 1:
                if lam is None: lam = c
                elif c != lam: return 'FAIL adjacent pair (%d,%d): %d common neighbours, expected %d' % (x, y, c, lam)
            else:
                if mu is None: mu = c
                elif c != mu: return 'FAIL non-adjacent pair (%d,%d): %d common neighbours, expected %d' % (x, y, c, mu)
    if mu is None: return 'FAIL no non-adjacent pair'
    # A^2 = kI + lam A + mu(J-I-A): diagonal entries are the degrees (= k), off-diagonal entries checked above.
    return 'OK srg(%d,%d,%d,%d); complement srg(%d,%d,%d,%d)' % (n, k, lam, mu, n, n - k - 1, n - 2 - 2 * k + mu, n - 2 * k + lam)

if __name__ == '__main__':
    bad = 0
    for fn in sys.argv[1:]:
        with open(fn) as fh:
            for ln, line in enumerate(fh, 1):
                if not line.strip(): continue
                n, rows = decode(line)
                res = check(n, rows)
                bad += not res.startswith('OK')
                print('%s:%d  n=%d  %s' % (fn, ln, n, res), flush=True)
    sys.exit(1 if bad else 0)
\end{lstlisting}

\section{The builder written from Section~\ref{sec:con}}\label{app:build}
The program below builds the six graphs of Constructions~\ref{con:pg18} and~\ref{con:160} (and the non-strongly-regular
product variant of the $232$-type) from the rules as stated, checks $\lambda$ and $\mu$ for all pairs, and writes graph6
files. $\F_{64}$ is $\F_2[x]/(x^6+x+1)$ with $g=x$, $\F_8^*=\langle g^9\rangle$, $\omega=g^9$ and $\{\zeta,\zeta^2\}=
\{g^{21},g^{42}\}$; cells and transversals are $0$-based.
\begin{lstlisting}
"""Builds the graphs of Constructions 2.3 and 2.8 of docs/paper/new_srgs_twoorbit.tex from the rules as worded there.
GF(64) = GF(2)[x]/(x^6+x+1), g = x; F8 = {0} u <g^9>; omega = g^9; zeta = g^21.  Variant 'B' = quotient rule (Q),
variant 'A' = product rule (P).  Checks lambda and mu on all pairs and writes paper_*.g6 to the current directory."""
import itertools, sys
P = 0b1000011
exp = [0]*126; log = [0]*64; x = 1
for i in range(63):
    exp[i] = x; log[x] = i; x <<= 1
    if x & 64: x ^= P
for i in range(63, 126): exp[i] = exp[i-63]
def mul(a, b): return 0 if a == 0 or b == 0 else exp[log[a]+log[b]]
def inv(a): return exp[(63-log[a]) % 63]
def pw(a, k): return 0 if a == 0 else exp[(log[a]*k) % 63]
F8 = [0] + [exp[9*i] for i in range(7)]
inF8 = lambda a: a == 0 or log[a] % 9 == 0
om = exp[9]
lab = [pw(om, i) for i in range(7)]      # c = omega^i
INF = 'inf'
pts = [INF] + F8
def vec(p): return (1, 0) if p == INF else (p, 1)
def br(a, b):
    a, b = vec(a), vec(b); return mul(a[0], b[1]) ^ mul(a[1], b[0])
def chi(A, B):
    a, b = A; c, d = B
    return mul(mul(br(a, c), br(b, d)), inv(mul(br(a, d), br(b, c))))
P2 = [frozenset(p) for p in itertools.combinations(pts, 2)]
E = sorted({frozenset((e, pw(e, 8))) for e in range(1, 64) if not inF8(e)}, key=sorted)
assert len(E) == 28
cube = {exp[21], exp[42]}
def tup(s): return tuple(sorted(s, key=str))
def g6(n, adj, fn):
    bits = [1 if j in adj[i] else 0 for j in range(1, n) for i in range(j)]
    bits += [0]*((6-len(bits) % 6) % 6)
    hdr = [n+63] if n < 63 else [126, 63+(n >> 12 & 63), 63+(n >> 6 & 63), 63+(n & 63)]
    open(fn, 'w').write(bytes(hdr+[63+int(''.join(map(str, bits[i:i+6])), 2) for i in range(0, len(bits), 6)]).decode()+'\n')
def check(name, n, adj):
    ks = {len(a) for a in adj}; lam = set(); mu = set()
    for u in range(n):
        assert u not in adj[u]
        for w in range(u+1, n):
            assert (w in adj[u]) == (u in adj[w])
            (lam if w in adj[u] else mu).add(len(adj[u] & adj[w]))
    print(name, 'v', n, 'k', ks, 'lambda', lam, 'mu', mu, flush=True)
def build(kind, var):
    V = []
    if kind in ('261', '280'):
        V = [('pc', p, c) for p in P2 for c in lab]
        V += [('pt', p, None) for p in pts] if kind == '261' else [('e', e, None) for e in E]
    else:
        V = [('ec', e, c) for e in E for c in lab] + [('pair', p, None) for p in P2]
    n = len(V); adj = [set() for _ in range(n)]
    def rel(X, Y):
        tx, ox, cx = X; ty, oy, cy = Y
        if tx in ('pc', 'ec') and ty == tx:
            d = mul(cy, inv(cx)) if var == 'B' else mul(cy, cx)
            if ox == oy: return kind == '261' and cx != cy
            s = len(ox & oy)
            if s == 1: return d == 1
            h = chi(tup(ox), tup(oy)); assert inF8(h) and h not in (0, 1)
            return d in (h, inv(h))
        if {tx, ty} == {'pc', 'pt'}:
            p, pt = (ox, oy) if tx == 'pc' else (oy, ox); return next(iter(pt)) in p
        if tx == ty == 'pt': return True
        if tx == ty == 'e': return False
        if {tx, ty} in ({'pc', 'e'}, {'ec', 'pair'}):
            p, e = (ox, oy) if tx in ('pc', 'pair') else (oy, ox)
            h = chi(tup(p), tup(e)); assert pw(h, 9) == 1
            return h in cube
        if tx == ty == 'pair': return len(ox & oy) == 1
        raise Exception((tx, ty))
    V = [(t, (frozenset([o]) if t == 'pt' else o), c) for t, o, c in V]
    for i in range(n):
        for j in range(i+1, n):
            if rel(V[i], V[j]): adj[i].add(j); adj[j].add(i)
    return n, adj
for kind, var in [('261', 'A'), ('261', 'B'), ('280', 'A'), ('280', 'B'), ('232', 'B'), ('232', 'A')]:
    n, adj = build(kind, var); check(f'{kind}{var}', n, adj); g6(n, adj, f'paper_{kind}{var}.g6')
# 160 #1
A4 = [s for s in itertools.permutations(range(4)) if sum(1 for i in range(4) for j in range(i) if s[j] > s[i]) % 2 == 0]
cells = [(r, c) for r in range(4) for c in range(4)]
V = [('cell', x) for x in cells] + [('flag', s, i, z) for s in A4 for i in range(4) for z in range(3)]
T = lambda s: {(j, s[j]) for j in range(4)}
col = lambda a, b: a != b and (a[0] == b[0] or a[1] == b[1])
def r160(X, Y):
    if X[0] == 'cell' and Y[0] == 'cell': return False
    if X[0] == 'flag' and Y[0] == 'cell': X, Y = Y, X
    if X[0] == 'cell':
        x = X[1]; s, i = Y[1], Y[2]; f = (i, s[i])
        return x not in T(s) and not col(x, f) and x != f
    s, i, z = X[1:]; s2, i2, z2 = Y[1:]
    t, t2 = T(s), T(s2); f, f2 = (i, s[i]), (i2, s2[i2]); m = len(t & t2); dl = (z2 - z) % 3
    if m == 1:
        a, b = f in t2, f2 in t
        if col(f, f2) and not a and not b: return dl == 0
        if f != f2 and not col(f, f2):
            if not a and not b: return dl != 0
            if a and not b: return dl == 2
            if b and not a: return dl == 1
        return False
    if m == 0: return col(f, f2) and dl != 0
    return False
n = len(V); adj = [set() for _ in range(n)]
for i in range(n):
    for j in range(i+1, n):
        if r160(V[i], V[j]): adj[i].add(j); adj[j].add(i)
check('160#1', n, adj); g6(n, adj, 'paper_160.g6')
\end{lstlisting}


\begin{thebibliography}{99}
\bibitem{BCS24} A.~E. Brouwer, D.~Crnkovi\'c and A.~\v{S}vob, A construction of directed strongly regular graphs
with parameters $(63,11,8,1,2)$, \emph{Discrete Math.} \textbf{347} (2024), 114146; arXiv:2404.03100.
\bibitem{BrouwerTable} A.~E. Brouwer, \emph{Parameters of strongly regular graphs}, online tables,
\url{https://aeb.win.tue.nl/graphs/srg/srgtab.html} (pages for $151\le v\le300$ accessed 11 and 12 October 2026).
\bibitem{BvM} A.~E. Brouwer and H.~Van Maldeghem, \emph{Strongly Regular Graphs}, Encyclopedia of Mathematics and
its Applications 182, Cambridge University Press, 2022, doi:10.1017/9781009057226.
\bibitem{Burnside} W.~Burnside, \emph{Theory of Groups of Finite Order}, 2nd ed., Cambridge University Press, 1911.
\bibitem{GAP} The GAP~Group, \emph{GAP -- Groups, Algorithms, and Programming}, Version 4.12.1, 2022,
\url{https://www.gap-system.org}.
\bibitem{IKTS} A.~A. Ivanov, M.~Kh. Klin, S.~V. Tsaranov and S.~V. Shpektorov, On the problem of computing the
subdegrees of transitive permutation groups, \emph{Russian Math. Surveys} \textbf{38}:6 (1983), 123--124,
doi:10.1070/RM1983v038n06ABEH003460.
\bibitem{KovalZ} A.~Kova\v{l}, New strongly regular graphs on open parameter sets of Brouwer's table, preprint,
Zenodo, 2026, doi:10.5281/zenodo.23210829.
\bibitem{KovalMO} A.~Kova\v{l}, Strongly regular graphs on $306$, $400$, $576$, $784$ and $1296$ vertices from
multi-orbit coset fusion and Bush-type Hadamard matrices, preprint, Zenodo, 2026, doi:10.5281/zenodo.23296158.
\bibitem{McKaySpence} B.~D. McKay and E.~Spence, Classification of regular two-graphs on $36$ and $38$ vertices,
\emph{Australas. J. Combin.} \textbf{24} (2001), 293--300.
\bibitem{nauty} B.~D. McKay and A.~Piperno, Practical graph isomorphism, II, \emph{J. Symbolic Comput.} \textbf{60}
(2014), 94--112; \code{dreadnaut} and \code{labelg} of nauty 2.8.8.
\bibitem{ORTools} L.~Perron and F.~Didier, \emph{CP-SAT}, OR-Tools, Google, \url{https://developers.google.com/optimization}
(version 9.15.6755, in the search image and in all enumerations of this paper).
\bibitem{TomLib} T.~Merkwitz, L.~Naughton and G.~Pfeiffer, \emph{TomLib, the GAP library of tables of marks},
Version 1.2.11, GAP package, 2024, \url{https://gap-packages.github.io/tomlib}.
\end{thebibliography}
\end{document}